\documentclass[12pt]{article}
\usepackage{amsmath,amssymb,amsfonts,mathtools}
\usepackage[letterpaper,top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm}
\usepackage{tikz-cd}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={Compact Weights and Enriched Distributive Laws},
  pdfauthor={Zhenyu Sun}}
\allowdisplaybreaks[1]

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\U}{\mathbb U}
\newcommand{\V}{\mathcal V}
\newcommand{\Spc}{\mathcal S}
\newcommand{\B}{\mathcal B}
\newcommand{\A}{\mathcal A}
\newcommand{\Lex}{\mathsf{Lex}}
\newcommand{\Coc}{\mathsf{Coc}}
\newcommand{\Log}{\mathsf{Log}}
\newcommand{\W}{\mathsf W}
\newcommand{\Mnd}{\mathsf{Mnd}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\lex}{\mathrm{lex}}
\newcommand{\cc}{\mathrm{cc}}
\newcommand{\geo}{\mathrm{geo}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\oo}{\infty}
\newcommand{\barP}{\overline P}
\DeclareMathOperator{\Map}{Map}
\DeclareMathOperator{\Fun}{Fun}
\DeclareMathOperator{\EFun}{EnrFun}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Nat}{Nat}
\DeclareMathOperator{\Alg}{Alg}
\DeclareMathOperator{\Adm}{Adm}
\DeclareMathOperator*{\colim}{colim}
\newcommand{\Universe}{\mathbb B}
\newcommand{\D}{\mathcal D}
\newcommand{\hV}{\widehat{\mathcal V}}
\newcommand{\bigP}{\widehat{\mathcal P}}
\newcommand{\eCat}{\operatorname{Cat}_{\V}}
\newcommand{\wt}{\operatorname{Wt}}
\newcommand{\modu}{\operatorname{Mod}}
\newcommand{\ind}{\operatorname{Ind}}
\newcommand{\lan}{\operatorname{Lan}}
\newcommand{\pair}[2]{\{#1,#2\}}

\title{Compact Weights and Enriched Distributive Laws}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle

\begin{abstract}
For a functor between small enriched categories, consider left
Kan extension of presheaves along the opposite functor. Suppose
the categories have finite conical limits and cotensors by
compact objects, and the functor preserves them. We prove that
the weighted limits preserved by all such extensions are exactly
those whose weights are compact as modules over their domains.
Fully faithful functors suffice to test necessity. The base is
presentably symmetric monoidal and compactly generated, with
compact unit and compact objects closed under tensor products.
The proof uses one category of elements for all compact tests.
For covariant maps of weights with varying domain, compactness
requires in addition that the domain be compact. These two classes
give the same free limit completion, obtained from the elementary
one by splitting idempotents. For each class between the elementary and the fibrewise compact
weights we construct a distributive law over free cocompletion.
Its space of strong monoidal realizations on the shuffle category
with both monads fixed is contractible. We identify the composite
with the free enriched logos monad and characterize its presentable
algebras by accessible enriched localizations preserving the
specified limits.
\end{abstract}

\setcounter{tocdepth}{1}
\hypersetup{bookmarksdepth=2}
\tableofcontents
\newpage

\section{Which weighted limits survive cocompletion?}

Let $f:A\to B$ be a functor between small categories enriched in
$\V$. The induced map $Pf$ on presheaves is left Kan extension
along $f^\op$. At $b\in B$ its value on $X:A^\op\to\V$ is
\begin{equation}\label{eq:first}
 (Pf)(X)(b)\simeq X\otimes_A B(b,f-).
\end{equation}
The right side preserves colimits in $X$. Suppose $A$ and $B$
have finite conical limits and cotensors by compact objects, and
$f$ preserves them. Which limits must \emph{every} such $Pf$
preserve? A weight $W:J\to\V$ works precisely when $W$ is
compact in the category of modules on $J$
(Theorem~\ref{thm:sharp}). Even if we restrict $f$ to fully
faithful functors that preserve all limits of fibrewise compact
weight between small categories admitting them, the answer is
the same.

Joyal, reporting on joint work with Anel, proposes two conjectures
about higher enriched topoi \cite[pp.~2290--2291]{AJ}. The first
characterizes presentable enriched topoi by exactness of colimit
evaluation. The second asks whether free cocompletion
takes categories with limits of compact weight to categories
with the same limits, and whether $Pf$ preserves those limits
whenever $f$ does. Here compactness is taken in a category of weights in
which the domain varies. We prove both assertions for the
morphisms of weights in \eqref{eq:weights}. In this convention
compactness of the pair requires both a compact module and a
compact domain (Proposition~\ref{prop:weight}).
The two notions of compactness give the same free limit
completion. A single compact weight splits coherent idempotents
(Proposition~\ref{prop:idem}).

For spaces, a finite-limit-preserving functor on a small finitely
complete category is a filtered colimit of corepresentables.
Applied to $B(b,f-)$, such a presentation turns the right side of
\eqref{eq:first} into a filtered colimit of evaluations of $X$.
The difficulty in carrying this argument over to $\V$ is already
visible for categories with cartesian product. Mapping out of the
unit of $\mathsf{Cat}_\infty$ gives the core of a category. The core
can forget every noninvertible arrow.

Kelly's argument for ordinary enriched categories
\cite[Proposition~6.9 and Theorem~6.11]{Kelly} suggests how to
recover this information. Keep the ordinary category of elements
and test its colimit at a cotensor $c^d$. If $F$ preserves this
cotensor, a point of $F(c^d)$ encodes a map $d\to F(c)$.
Taking $d$ to be the walking arrow recovers the space of arrows
in the example. The same index category works for every compact $d$.

Day and Lack used flatness and small full subcategories to control
limits of small enriched presheaves
\cite[Proposition~4.3 and Remark~6.6]{DayLack}.
Garner and Lack related exactness of free cocompletion to
localizations in ordinary enriched category theory
\cite[Propositions~2.3, 2.4 and 2.6]{GarnerLack}.
For the converse in Theorem~\ref{thm:sharp} we construct
$f$ and $b$ so that \eqref{eq:first} computes any given filtered
colimit. For large hom objects, full subcategories can be too
large. We replace them by stages of a filtered colimit.

Under the distributivity hypothesis, Joyal also describes the
free enriched logos, its monad and the proposed crossing of the
two completions \cite[p.~2291]{AJ}. To prove coherence we adapt
the word construction of \cite[Sections~4--6]{Previous}.
We point each word by its composite unit. This avoids computing
all endomorphisms of the identity on enriched categories.
A retraction then gives uniqueness with the two monads fixed,
even after forgetting the points. The localization criterion
(Theorem~\ref{thm:present}) uses only the exactness arguments
and the descent of exactness along a split map.

\subsection{The base and the weights}

Categories are $\infty$-categories. Fix Grothendieck universes
$\U=V_\kappa\in\Universe=V_\nu$ for strongly inaccessible
$\kappa<\nu$. We use a further universe for functor categories.
Small means $\U$-small and large means $\Universe$-small.
Let $\V$ be a presentably symmetric monoidal category in the small
universe convention, with tensor preserving colimits separately.
Put $\D=\V^\omega$, choosing a small model. Throughout we assume
\begin{equation}\label{eq:hyp}
 \V\simeq\ind_\omega^\U(\D),\qquad
 \one\in\D,\qquad d\otimes e\in\D\quad(d,e\in\D).
\end{equation}
Here compact means $\omega$-compact, as in \cite[p.~2290]{AJ}.
Write $[d,-]$ for internal hom, $\Gamma=\Map_\V(\one,-)$, and
$A_0$ for the ordinary underlying $\infty$-category of an enriched
category $A$. Thus $\Map_{A_0}(x,y)=\Gamma A(x,y)$.

A weight consists of a small enriched category
$J$ and a covariant enriched functor $W:J\to\V$. Write
$\modu(J)=[J,\V]_0$ for the underlying category of such functors.
The weighted limit $\pair W F$ of $F:J\to A$ represents
\begin{equation}\label{eq:limit}
 A(x,\pair W F)\simeq
 \underline{\operatorname{Hom}}_{[J,\V]}(W,A(x,F-)).
\end{equation}
A colimit with weight $W$ uses a diagram on $J^\op$. Universality
in \eqref{eq:limit} is tested in the enriching category.

We use the complete enriched categories of Gepner and Haugseng
\cite{GH}. For weighted colimits we use the equivalent model of
left enriched categories. The comparison identifies hom objects
and the categories of enriched functors
\cite[Example~2.139 and Remark~2.140]{BiEnr}.
Write $\EFun(A,B)=[A,B]_0$ for the category of enriched functors and
transformations, formed in an ambient universe if necessary.
Its core is the mapping space of enriched categories.
Superscripts specify full subcategories. We reserve $\Fun$ for
ordinary functors. For the internal hom and its end formula see
\cite[Theorems~4.102 and 4.119]{BiEnr}. These statements use a
small source and target. For a small source and a locally small
target such as $\V$, compute the end for a pair of functors in a
small full subcategory containing their images. Full inclusion
does not change the transformation object. Indeed, transformations
with any parameter between the two functors factor through the
same full subcategory, since all their component maps and
coherences do. This also gives currying by testing on small
families of functors. For large sources we use the same argument
in $\Universe$ over the enlarged base of
Section~\ref{sec:big}.
With the base fixed, the hom-object criterion of
\cite[Corollary~3.21 and Remark~3.22]{Heine} gives the colimit
version of \eqref{eq:limit}. Symmetry lets us use the same base
when taking opposites. For Yoneda and pointwise
colimits we use \cite[Theorems~2.157 and 3.102]{Heine}.

We can test compactness in $\modu(J)$ or let $J$ vary. For the
latter we specify the morphisms left implicit in \cite{AJ}.
Over the category $\eCat^{\rm sm}$ of small $\V$-categories we
take the cartesian Grothendieck construction for restriction,
\begin{equation}\label{eq:weights}
 \wt(\V)=\int_{J\in\eCat^{\rm sm}}\modu(J).
\end{equation}
An arrow $(J,W)\to(K,H)$ consists of $u:J\to K$ and a module map
$W\to u^*H$. Thus the fibre of the mapping space over $u$ is
$\Map_{\modu(J)}(W,u^*H)$. In particular, maps in the fibres may
be noninvertible. Enriched left Kan extension gives the cocartesian
transports. We write
\[
 \Omega=\omega(\V)=\wt(\V)^\omega,\qquad
 \Phi=\{(J,W)\mid W\text{ is compact in }\modu(J)\}.
\]
A scale is a class of weights invariant under equivalence.
An $\alpha$-lex category has all $\alpha$-weighted limits, and an
$\alpha$-lex map preserves them. Cocompleteness and cocontinuity
refer to all small enriched weights.

The \emph{elementary weights} are the constant unit weights on the
free enrichments of the empty category and the cospan, and the
weights $d\in\D$ on the free enrichment of a point. They give
respectively terminal objects, pullbacks and cotensors by compact
objects. By the constant unit on a free enrichment we mean the
module corresponding to the ordinary constant diagram at $\one$
under change of base (Corollary~\ref{cor:elem}). Its action on
the additional enriched homs is determined by that correspondence.
We write $\mathcal E$ for this class, up to equivalence
of pairs. Conical limits here and throughout are enriched
conical limits. In particular, their defining cones are seen as
limits by each enriched representable.

\subsection{The distributive law}

Let $P$ freely adjoin all small weighted colimits and $Q=Q_\alpha$
freely adjoin $\alpha$-limits. We write $y_C:C\to PC$ and
$i_C:C\to QC$ for their units, $e_E:PE\to E$ and $a_A:QA\to A$
for the respective evaluations when defined. In particular, for
$\alpha=\Omega$ we write $Q_\omega$ for $Q_\Omega$. An
$\alpha$-logos has both structures and its colimit evaluation is
$\alpha$-lex. A geometric functor preserves both structures.

\begin{theorem}\label{thm:main}
Assume \eqref{eq:hyp}. A weight $(J,W)$ is compact in \eqref{eq:weights}
if and only if $J$ is compact in $\eCat^{\rm sm}$ and $W$ is compact
in $\modu(J)$. In particular, $\mathcal E\subseteq\Omega\subseteq\Phi$.
We use either of the size conventions of
Section~\ref{sec:large} for enriched categories. For any scale $\mathcal E\subseteq\alpha\subseteq\Phi$, the following
statements hold.
\begin{enumerate}
\item If $A$ is $\alpha$-lex then $PA$ is $\alpha$-lex. For every
$\alpha$-lex functor $f:A\to B$ between such categories, $Pf$ is
$\alpha$-lex. The unit and multiplication of $P$ at $A$ are
$\alpha$-lex.
\item There is
a homotopy coherent distributive law
\[
 \lambda:QP\longrightarrow PQ,\qquad
 \lambda_C=a_{PQC}\,Q(Pi_C),
\]
where $\lambda_C$ is the $\alpha$-lex extension of $P i_C$ along
$i_{PC}$. The space of strong monoidal realizations of the
shuffle category with the two coherent monads fixed is
contractible (Theorem~\ref{thm:coherent}).
\item The composite $PQ$ is equivalent as a monad to the monad of
the free $\alpha$-logos adjunction. Its Eilenberg--Moore category
is equivalent over enriched categories to the category of
$\alpha$-logoi and geometric functors.
\end{enumerate}
\end{theorem}

Only the characterization of $\Omega$ uses the morphisms in
\eqref{eq:weights}. The preservation argument uses just the bounds
on $\alpha$. Corollary~\ref{cor:independence} shows that all
these scales give equivalent composite monads. Before applying
$P$, retracts account for the difference between the elementary
and fibrewise compact completions (Proposition~\ref{prop:idem}).
Section~\ref{sec:large} treats large locally small
$\V$-categories and large categories with hom objects in
$\hV=\ind_\omega^\Universe(\D)$, keeping the original small weights
at every iteration. Section~\ref{sec:present} treats presentable
algebras.

\section{Compactness of a weight}\label{sec:weight}

Even for spaces, the two tests for compactness are independent.
On an infinite small discrete category $J$ the module $J(j,-)$ is
compact by evaluation. The category $J$ is the filtered union of
its finite subsets, and its identity cannot factor through one of
them. Conversely, a point is a compact shape, but the module on it
given by an infinite discrete space fails the same finite-subset
test.

A compact weight can even have a noncompact value. Let $J$ be
the free category on one object and one endomorphism, viewed
as an $\infty$-category. A functor out of $J$ selects an object
and an endomorphism. Its space of choices is the pullback of
the arrow space along the diagonal of the object space. This
finite limit commutes with filtered colimits by
Lemma~\ref{lem:seg} for spaces, so $J$ is compact. The module
$J(*,-)$ is compact by evaluation, yet its value is the infinite
discrete space $\mathbb N$. Thus the test here differs from the
objectwise finiteness conditions of \cite[Section~2]{GarnerLack}.

\subsection{Filtered colimits with varying domain}

To compute the fibre of a map of weights we will need to follow a
point as its domain varies. We first do this for hom objects and
then for the values of a module. All filtered diagrams in this
section are small in the universe in use.

\begin{lemma}\label{lem:seg}
Let $J=\colim_i J_i$ be a filtered colimit of small enriched
categories. In complete presentations its space of objects is the
colimit of the spaces of objects. For points represented at a common
stage $r$,
\[
 J(x,y)\simeq\colim_{(r\to i)}J_i(x_i,y_i).
\]
Consequently, $J\mapsto J_0$ preserves filtered colimits.
The category $\eCat^{\rm sm}$ is compactly generated.
\end{lemma}

\begin{proof}
Use the Segal presheaf model of enriched categorical algebras
\cite[Remark~4.5.2 and Theorem 4.5.3]{GH}, with completeness
\cite[Corollary~5.2.10]{GH}. We describe the restriction to compact labels
to keep track of the cardinal at which these colimits are computed. The test category is the cartesian fibration over $\Delta$
with fibre $\D^n$ over $[n]$. Pullback along $[m]\to[n]$ takes
successive block tensors, inserting the unit for an empty block.
It stays in $\D$ by \eqref{eq:hyp}. Thus the tests are finite
strings of compact labels. The value on the
empty string is the space of objects. Over a pair of endpoints
the one-edge values have the form
$d\mapsto\Map_\V(d,H)$ on $\D^\op$. A presheaf on $\D$ has this
form precisely when it takes finite colimits to limits, by
$\V=\ind_\omega(\D)$ and finite-colimit closure of $\D$.
Equivalently, this test on one-edge values is taken in spaces
over the space of endpoint pairs. In particular, the empty limit
in the slice is the endpoint base itself. The Segal equations
recover the other strings by finite pullbacks.

To recover a presheaf on all labels, for each $n$
extend the presheaf on $n$ labels to $\V^n$ contravariantly by
taking limits over compact presentations. This is right Kan
extension along $(\D^n)^\op\hookrightarrow(\V^n)^\op$, since
$\V^n\simeq\ind_\omega(\D^n)$ for finite $n$. The endpoint
description shows that the resulting one-edge fibres on $\V$
are represented by the same $H$ and hence satisfy the full
continuity requirement. The Segal comparisons extend by commuting
limits. For each ordinal map the functor taking tuples to their
successive block tensors takes compact tuples to compact tuples.
It preserves filtered colimits by separate continuity and
cofinality of the filtered diagonal, including constant unit
entries for empty blocks. Consequently, precomposing a
contravariant extension with this functor gives the extension
of its restriction. Factoring arrows of the label fibration as
fibre arrows and cartesian arrows now extends the structure maps.
For a string of ordinal maps both ways of extending a composite
restrict to the given map on compact tuples. Restriction is fully
faithful on functors taking filtered colimits to limits in each
degree. Hence these identifications extend coherently, by the
same full faithfulness on diagrams of such functors.

Take a filtered colimit pointwise on these strings. Segal
equations are preserved. For endpoints from a stage the one-edge
fibre is the filtered colimit of the corresponding fibres, since
finite limits of spaces commute with filtered colimits. Its
representing object is the colimit of the hom objects by compactness
of the labels. Completeness is checked on the unit-labelled Segal
space. The subspace of equivalence edges is the union of components
with a two-sided inverse up to homotopy. An edge, its inverse and the
two triangle witnesses occur at a common stage, as do identifications
of edges. Thus formation of the equivalence subspace commutes with
filtered colimits. Conversely, every equivalence edge at a stage remains an equivalence.
Since a union of components includes all higher simplices on those
components, the completeness map is still an equivalence. This proves the computation and the
assertion about $J_0$.

All conditions impose locality in presheaves on a small category. For example, for a finite colimit
$d=\colim_{k\in K}d_k$ of labels, with $O$ the object space and
$H_d$ the total one-edge space, the test is
\[
 H_d \longrightarrow
 O^2\times_{\lim_{K^\op} O^2}\lim_{K^\op} H_{d_k}.
\]
It is represented by a map of small colimits of the testing
presheaves. Completeness uses the walking equivalence on the unit
label. This is a small set of conditions, so the model is an
accessible localization. The inclusion preserves filtered colimits
by the calculation above. Hence the reflected representables are
compact and jointly detect equivalences.

For later use, let $\mathcal H$ be the full finite-colimit closure
of any small family of compact objects jointly detecting equivalences
in a presentable category $\mathcal C$. Then $\mathcal H$ is essentially
small and consists of compact objects. For $X\in\mathcal C$ the index
$\mathcal H_{/X}$ of maps into $X$ is filtered, since it has finite
colimits. The map
\[
 \colim_{(h\to X)\in\mathcal H_{/X}}h\longrightarrow X
\]
is an equivalence. Indeed, mapping out of each $h'\in\mathcal H$
commutes with this colimit and gives the category-of-elements
formula for $\Map_{\mathcal C}(-,X)|_{\mathcal H^\op}$ evaluated at
$h'$ \cite[Lemma~5.1.5.3]{HTT}. Applying this to the reflected
representables proves compact generation.
\end{proof}

For weights, the transition maps in a filtered diagram need not be
cocartesian. The next lemma explains why one can still compute
values at a point by passing to a tail.

\begin{lemma}\label{lem:project}
A filtered diagram $(J_i,W_i)$ has a colimit $(J,W)$ in
\eqref{eq:weights}, with $J\simeq\colim_i J_i$. Given a point $x$
from a stage $r$, write $x_i$ for its images. Then
\[
 W(x)\simeq\colim_{i\ge r} W_i(x_i),
\]
where we pass to a cofinal directed poset under $r$ and use
$r$ again for a chosen index in this poset.
\end{lemma}

\begin{proof}
For a specified point first pass to the cofinal undercategory
of its stage, so the point has compatible images throughout.
A cofinal directed poset is available by
\cite[Proposition~5.3.1.16]{HTT}. Set $J=\colim_i J_i$, write $u_i:J_i\to J$ for the structure maps
and take $W=\colim_i (u_i)_!W_i$ in $\modu(J)$. A map out of
this pair is a map out of the colimit of the shapes together with
compatible weight maps, by the Kan extension adjunction. On the
cofinal tail $i\ge r$ the pointwise coend formula gives
\[
 W(x)\simeq\colim_i\int^{t\in J_i} J(u_it,x)\otimes W_i(t).
\]
For $r\le i\le k$ put
\[
 T(i,k)=\int^{t\in J_i}
 J_k(u_{ik}t,x_k)\otimes W_i(t).
\]
Here $u_{ik}:J_i\to J_k$ is the transition. To see the whole
diagram on pairs $i\le k$, pull the source family $(J_i,W_i)$
back to the arrow category of the index. Cocartesian transport
over the tautological arrow of shapes gives the family
$(J_k,(u_{ik})_!W_i)$ at the target. Evaluation at $x_k$ gives
$T(i,k)$, including all its coherences. In the first variable
the maps use $(u_{ii'})_!W_i\to W_{i'}$ for $i\le i'\le k$,
pushed forward to $J_k$. In the second they use the units of
Kan extension. This construction allows arbitrary transition
maps of weights.
For fixed $i$ the hom modules $J_k(u_{ik}-,x_k)$ have colimit
$J(u_i-,x)$ by Lemma~\ref{lem:seg} and pointwise computation.
The coend preserves this colimit, so $\colim_{k\ge i}T(i,k)$ is
the $i$th term of the preceding display. It also computes the left Kan extension of $T$ along the first
projection at $i$. In the indexing poset of pairs $(h,k)$ with
$h\le i$, the subposet $(i,l)$ with $l\ge i$ is final, since the
permitted $l$ above any given pair form a nonempty directed poset.
Finally the diagonal is final in the poset of pairs, since
$(i,k)\mapsto k$ is left adjoint to it. Thus $W(x)$ is the colimit
of $T(i,i)\simeq W_i(x_i)$ by co-Yoneda. Under this identification
$T(i,i)\to T(i,k)\to T(k,k)$ evaluates the given map
$W_i\to u_{ik}^*W_k$ at $x_i$, by the Kan adjunction identities.
\end{proof}

\begin{proposition}\label{prop:weight}
With convention \eqref{eq:weights}, a pair $(J,W)$ is compact if
and only if $J$ is compact in $\eCat^{\rm sm}$ and $W$ is compact
in $\modu(J)$. In particular, $\Omega$ is essentially small.
\end{proposition}

\begin{proof}
The projection to shapes has right adjoint $K\mapsto(K,\top_K)$,
where $\top_K$ is the module constant at the terminal object. This right adjoint preserves
filtered colimits by Lemma~\ref{lem:project}. Hence a compact pair
has compact shape. Apply compactness of the pair to a filtered
diagram of modules over the constant shape $J$, with identity
transition on the shape. Its colimit is the fibre colimit since the index is weakly contractible. Pull
back the mapping spaces over $\id_J$ in $\Map(J,J)$. Filtered
colimits commute with this pullback in spaces, giving compactness
of $W$ in the fibre.

Conversely, assume both compactness conditions. Take a filtered diagram $(K_i,H_i)$ with colimit $(K,H)$.
On the bases of the mapping spaces the comparison is an equivalence
by compactness of $J$. After passing to a directed poset, test the fibres at a map $u:J\to K$
represented by $u_r:J\to K_r$, writing $u_i$ for its transitions.
On a cofinal tail, take the pullback along this compatible family
of points. By commutation of finite limits with filtered colimits
the fibre comparison is
\[
 \colim_{i\ge r}\Map_{\modu(J)}(W,u_i^*H_i)
 \longrightarrow \Map_{\modu(J)}(W,u^*H).
\]
The natural map $\colim_i u_i^*H_i\to u^*H$ is an equivalence
pointwise by Lemma~\ref{lem:project}. Compactness of $W$ proves the
claim. Compact shapes form an essentially small class by
Lemma~\ref{lem:seg}, and each fibre is presentable with an essentially
small class of compact objects.
\end{proof}

\begin{corollary}\label{cor:elem}
One has $\mathcal E\subseteq\Omega\subseteq\Phi$.
\end{corollary}

\begin{proof}
For any small ordinary category $K$, let $\V[K]$ denote free
enrichment along $\Spc\to\V$, $S\mapsto S\otimes\one$.
Change of base gives
\[
 \Map_{\eCat^{\rm sm}}(\V[K],J)
 \simeq \Map_{\mathsf{Cat}_\infty}(K,J_0)
\]
by \cite[Example~4.3.20 and Proposition~5.7.17]{GH}.
At the level of functor categories this gives
\[
 \EFun(\V[K],A)\simeq\Fun(K,A_0).
\]
Indeed, in degree $n$ of the complete Segal nerve use
$\V[[n]]\otimes\V[K]\simeq\V[[n]\times K]$
and then apply change of
base to $[n]\times K$ in a universe containing $A$. Before completion the free
enrichment has homs $\Map_K(x,y)\otimes\one$, so it carries
products to enriched tensor products. Completion is monoidal
\cite[Corollary~5.7.15]{GH}.

In particular $\modu(\V[K])\simeq\Fun(K,\V)$.
Mapping from the constant unit weight into $H$ gives
$\lim_K\Gamma H$. Mapping from its tensor with any $v\in\V$
gives $\lim_K\Map_\V(v,H(-))$. Hence the weight gives conical
limits, and dually conical colimits on diagrams of shape $K^\op$.
For $K$ empty, a cospan or a point, $\V[K]$ is compact by
Lemma~\ref{lem:seg} since these shapes are finite. The constant
unit weight is compact as $\lim_K\Gamma$ commutes with filtered
colimits for these shapes.
On the free point each $d\in\D$ is a compact module and its limit
is cotensor by $d$. Apply Proposition~\ref{prop:weight}.
\end{proof}

\subsection{Commutation with filtered colimits}

\begin{lemma}\label{lem:commute}
If $W$ is compact in $\modu(J)$ then the enriched limit functor
$\pair W -:[J,\V]\to\V$ preserves filtered colimits.
\end{lemma}

\begin{proof}
For $d\in\D$ the functor $[d,-]$ on $\V$ preserves filtered
colimits. Indeed, testing against $e\in\D$ reduces this to compactness
of $e\otimes d$. The right adjoint to $d\otimes-$ on modules is
computed by $[d,-]$ pointwise, so $d\otimes W$ is compact. For
a filtered diagram $H_i$ we obtain
\[
\begin{aligned}
 \Map_\V(d,\pair W{\colim_i H_i})
 &\simeq\Map_{\modu(J)}(d\otimes W,\colim_i H_i)\\
 &\simeq\colim_i\Map_{\modu(J)}(d\otimes W,H_i)\\
 &\simeq\Map_\V(d,\colim_i\pair W{H_i}).
\end{aligned}
\]
The equivalences identify the canonical comparison after testing
by every $d$, which proves the claim.
\end{proof}

\begin{remark}\label{rem:retract}
For small $J$ the category $\modu(J)$ is presentable, with colimits
computed pointwise \cite[Proposition~2.156 and Theorems~2.157, 3.102]{Heine}. The modules
\[
             d\otimes J(j,-),\qquad j\in J,\quad d\in\D,
\]
are compact and jointly detect equivalences, since mapping out of
one of them gives $H\mapsto\Map_\V(d,H(j))$. By the last paragraph
of the proof of Lemma~\ref{lem:seg}, every module is a filtered
colimit of iterated finite colimits of these generators. For a
compact module its identity factors up to homotopy through one
stage, exhibiting it as a retract. In particular, in a complete
enriched presheaf category a limit of fibrewise compact weight is a
retract of an iterated finite limit of cotensors of diagram values.
We will use the splitting of these retracts in presheaves. An
arbitrary category with finite limits need not split all coherent
idempotents.
\end{remark}

\section{Filtered presentations from cotensors}\label{sec:density}

We now turn to the second factor of \eqref{eq:first}. To commute
its pairing with a weighted limit we extend the presentation of
\cite[Proposition~6.9 and Theorem~6.11]{Kelly} to enriched
$\infty$-categories. The element category will index a single
filtered colimit in the enriched functor category.

Let $A$ be a small enriched category with the elementary limits.
For $d\in\D$ write $c^d$ for the cotensor, so that
$A(t,c^d)\simeq[d,A(t,c)]$. Denote the corepresentable at $a$
by $h^a=A(a,-)$. For an enriched $F:A\to\V$ define
\[
 G:A_0\longrightarrow\Spc,\qquad G(a)=\Gamma F(a),\qquad
 I_F=\left(\int_{A_0}G\right)^\op .
\]
The integral denotes the total category of the left fibration
classified by $G$. Equivalently,
$I_F$ is the category of elements of $G$ regarded as a presheaf
on $A_0^\op$. The opposite in this formula determines the direction
of the maps between the $h^a$.

\begin{theorem}[Filtered presentation]\label{thm:flat}
If $F$ preserves the elementary limits, then $I_F$ is filtered and
the canonical map
\begin{equation}\label{eq:density}
 \colim_{(a,x)\in I_F}h^a\longrightarrow F
\end{equation}
is an equivalence of enriched functors. Conversely, any small filtered
colimit of corepresentables preserves all existing limits in $A$
whose weights belong to $\Phi$.
\end{theorem}

\begin{proof}
Applying $\Gamma$ to the hom objects defining the terminal object
and pullbacks shows that $A_0$ has these limits. They generate all
finite limits, and $G$ preserves them
because $F$ preserves the given cones and $\Gamma$ preserves limits.
Write $T=\int_{A_0}G$. Given a diagram $(a_k,x_k)$ of finite
simplicial shape $K$ in $T$, let $a=\lim_K a_k$. The compatible
family $(x_k)$ gives $x\in G(a)$ via $G(a)\simeq\lim_K G(a_k)$.
For any $(b,z)$ the formula for a left fibration gives
\[
 \Map_T((b,z),(a,x))\simeq
 \Map_{A_0}(b,a)\times_{G(a)}\{x\},
 \qquad f\longmapsto G(f)z
\]
where the last expression specifies the map to $G(a)$.
This pullback is the limit of the corresponding pullbacks for
$(a_k,x_k)$. Thus $T$ has finite limits, including the terminal
object, so $I_F=T^\op$ is filtered.

Enriched Yoneda identifies
$\Map_{\modu(A)}(h^a,F)$ with $G(a)$ naturally in $a$. In particular
$I_F$ is the pullback of the slice $\modu(A)_{/F}$ along the
corepresentable embedding $A_0^\op\to\modu(A)$. This supplies the
coherent cocone in \eqref{eq:density}.

Write $H=\colim_{I_F}h^a$ and let $\eta:H\to F$ be the map of
\eqref{eq:density}. Compactness of the unit identifies
$\Gamma\eta_t$ with the ordinary density equivalence
\[
 \colim_{(a,x)\in I_F}\Map_{A_0}(a,t)\simeq G(t)
\]
for every $t$. The functor $H$ preserves cotensors by compact $d$,
since the $h^a$ preserve them and $[d,-]$ preserves filtered colimits
by the proof of Lemma~\ref{lem:commute}. Naturality of the cotensor
comparison gives a square
\begin{equation}\label{eq:chain}
\begin{tikzcd}[column sep=large,row sep=large]
 \Gamma H(c^d) \arrow[r,"\Gamma\eta_{c^d}"] \arrow[d,"\simeq"'] &
 \Gamma F(c^d) \arrow[d,"\simeq"] \\
 \Map_\V(d,H(c)) \arrow[r,"{\Map_\V(d,\eta_c)}"'] &
 \Map_\V(d,F(c)).
\end{tikzcd}
\end{equation}
In particular, the lower arrow tests the given cocone map. At the stage indexed by $(a,x)$ it sends $p:d\to A(a,c)$ to
\[
 d\simeq d\otimes\one\xrightarrow{p\otimes x}
 A(a,c)\otimes F(a)\longrightarrow F(c).
\]
The upper arrow and both vertical arrows are equivalences, so
$\Map_\V(d,\eta_c)$ is an equivalence for every compact $d$.
Compact generation gives the assertion. Conversely, corepresentables
preserve existing weighted limits by definition. Apply
Lemma~\ref{lem:commute} to their pointwise filtered colimit.
\end{proof}

In particular, passing to ordinary spaces of elements gives
\[
 \EFun^{\mathcal E\text{-}\lex}(A,\V)
                \simeq\ind_\omega(A_0^\op).
\]
Indeed $F\mapsto\Gamma F$ takes corepresentables to ordinary
representables and preserves filtered colimits. On maps out of
a corepresentable it induces an equivalence by Yoneda. Taking
limits in the source variable gives full faithfulness by
\eqref{eq:density}. Every filtered diagram of representables lifts
along $A_0^\op\to\modu(A)$, proving essential surjectivity.
Compare \cite[Theorem~6.11(iv)]{Kelly}.

\subsection{Why the cotensors enter}

Consider the chain $\V=\{0<m<1\}$ with cartesian tensor.
It is cocomplete and all objects are compact, since any filtered
diagram attains its supremum. Thus it satisfies \eqref{eq:hyp}, with
$[x,y]=1$ for $x\le y$ and $[x,y]=y$ otherwise. Give $A=\V$ its
self-enrichment and put
\[
                     F(0)=F(m)=m,\qquad F(1)=1.
\]
This defines an enriched functor since $[x,y]\le [Fx,Fy]$.
It preserves finite meets, which are conical limits here because
$[x,-]$ preserves meets. The cotensor comparison at $0$ fails, since
\[
              F(0^m)=m,\qquad F(0)^m=1.
\]
Only $F(1)$ admits a map from the unit. Thus $I_F$ has one object
and the comparison in \eqref{eq:density} is $h^1\to F$. At $0$ it
is the strict inequality $0<m$. In \eqref{eq:chain} the right-hand
vertical map fails to be invertible for $c=0$, $d=m$.

The elementary limits must also exist in the domain for the proof
of Theorem~\ref{thm:flat} to apply. For the distinction between flatness and
filtered presentations in ordinary enriched category theory, see
\cite{LT}.

\subsection{The Kan extension}

\begin{corollary}\label{cor:tensor}
Let $A$ be small with the elementary limits and let $F:A\to\V$
preserve them. The pairing
\[
 [A^\op,\V]\longrightarrow\V,\qquad
 X\longmapsto X\otimes_A F=\int^{a\in A}X(a)\otimes F(a)
\]
preserves all limits of fibrewise compact weight.
\end{corollary}

\begin{proof}
For $X:J\to[A^\op,\V]$ and $(J,W)\in\Phi$ we have
\[
\begin{aligned}
 \bigl(\pair W X\bigr)\otimes_A F
 &\simeq \colim_{I_F} \pair W{X(-)(a)}\\
 &\simeq \left\{W,\colim_{I_F}X(-)(a)\right\}\\
 &\simeq \pair W{X(-)\otimes_A F}.
\end{aligned}
\]
For the outer equivalences use the two module actions over the
symmetric base \cite[Theorems~3.39, 3.102 and
Corollary~3.43]{Heine}. More explicitly, the maps $h^a\to F$
induce in $\modu(J)$ a map
\[
             \colim_{(a,x)\in I_F}X(-)(a)
                       \longrightarrow X(-)\otimes_A F.
\]
Here the coend and co-Yoneda are enriched natural in the
presheaf variable. The map is an equivalence by pointwise
evaluation, \eqref{eq:density} and cocontinuity in the weight.
The middle equivalence is the canonical comparison of
Lemma~\ref{lem:commute}. Thus the composite is the weighted
limit comparison.
\end{proof}

\begin{proposition}[Exact Kan extension]\label{prop:lan}
Suppose $A$ is small with the elementary limits and $f:A\to B$
carries them to limits in a locally small $B$. The enriched extension
\[
 f_!:[A^\op,\V]\longrightarrow[B^\op,\V],\qquad
 f_!X=\lan_{f^\op}X
\]
preserves every $\Phi$-limit. For large $B$ the target is the
full subcategory of $[B^\op,\hV]$ on functors with values in
$\V$. Here we change the source to the base $\hV$ as in
Section~\ref{sec:big}. The target may have large hom objects.
The Kan extension takes small values since the coend is small.
Small weighted limits also take small values by their pointwise
end formula and the same change of base.
\end{proposition}

\begin{proof}
For $b\in B$ put $F_b=B(b,f-)$. The representable $B(b,-)$
preserves existing weighted limits. Thus $F_b$ satisfies
Theorem~\ref{thm:flat}. Formula \eqref{eq:first} and
Corollary~\ref{cor:tensor} prove exactness after evaluation at
$b$. The canonical comparison is an equivalence since this holds
for every $b$. This proof tests a single natural comparison
at each $b$, so it requires no functorial choice of presentations.
\end{proof}

\section{Relative completions and large categories}\label{sec:large}

A presheaf category on a small source contains all small weighted
limits. For a large source the free cocompletion is only a full
subcategory of the ambient presheaves, and closure under the limits
in question needs proof. We first place both constructions in the
same universe. When hom objects are small we can work on a common
full subcategory. For large hom objects we will instead lift a
diagram to one stage of a filtered colimit.

\subsection{Changing the universe}\label{sec:big}

Put $\hV=\ind_\omega^\Universe(\D)$. The tensor on $\D$ extends
by separate preservation of filtered colimits. Since it preserves
finite colimits in each variable on $\D$, the extension preserves
all $\Universe$-small colimits separately. The embedding
$\V\hookrightarrow\hV$ is fully faithful and strong monoidal by
the common formula on filtered presentations. In the model by
finite-limit-preserving presheaves on $\D^\op$ it preserves
$\U$-small limits.

We will use the following observation twice. For a small test category
$T$ let $b$ be the inclusion of small-valued presheaves on $T$ into
large-valued ones. Let $S$ be a small set of maps of small-valued
presheaves. The two reflections at $S$ and $bS$ satisfy
\[
                       bL_S X\simeq L_{bS}bX .
\]
Indeed, $b$ preserves small colimits pointwise. The inverse image
under $b$ of the $bS$-local equivalences is therefore strongly
saturated for small colimits and contains $S$. It contains every
localization unit $X\to L_S X$ by \cite[Remark~5.5.4.10 and
Proposition~5.5.4.15]{HTT}. Full faithfulness makes $bL_S X$
local for $bS$, proving the formula.

Apply this to the finite-colimit relations on $\D$. Computing a
colimit pointwise and then reflecting shows that $\V\hookrightarrow
\hV$ preserves small colimits. Testing against every $d\in\D$ also
shows that it preserves internal homs between objects of $\V$.
For a small $\V$-category $D$ the inclusion
\[
               [D^\op,\V]\longrightarrow[D^\op,\hV]
\]
is fully faithful as an enriched functor. The ends computing hom
objects involve only small limits and internal homs of small objects.
The same end and coend formulas give preservation of small weighted
limits and colimits. In particular, a weight in $\Phi$ remains
fibrewise compact after enlargement by Remark~\ref{rem:retract},
and Lemma~\ref{lem:commute} applies in $\hV$.

\subsection{The two free adjunctions}

For a large $\hV$-category $A$ write $\bigP A=[A^\op,\hV]$.
Let $PA$ be the full subcategory generated by the representables
under the original small weighted colimits. To form $QA$ take the
closure of the corepresentables in $[A,\hV]$ under colimits with
weights in $\alpha$, then pass to the opposite. The two embeddings
\[
                 y_A:A\to PA,\qquad i_A:A\to QA
\]
are fully faithful.

We apply the free weighted completion theorem in $\Universe$
over $\hV$. Here the original small weights have a set of
representatives, even when that set is too large for $\U$.
Regard each $J$ and $W$ as defined over $\hV$ by the preceding
change of base. For colimits use $J^\op$ and the corresponding
presheaf $W$ with identity scalar map on $\hV$
\cite[Definition~3.24]{Heine}. Thus the only colimits adjoined
are those specified by the original weights. We take either the
whole set or the subset representing $\alpha$ and impose no
relations \cite[Proposition~3.100 and Corollary~3.101]{Heine}.
We obtain
\begin{equation}\label{eq:adj}
 \EFun^\cc(PA,E)\simeq\EFun(A,E),\qquad
 \EFun^{\alpha\text{-}\lex}(Q A,D)\simeq\EFun(A,D)
\end{equation}
for cocomplete $E$ and $\alpha$-lex $D$. For the second equivalence
apply free cocompletion to $A^\op$ with target $D^\op$ and take
opposites of both functor categories. Passing to cores gives the
adjunctions defining the monads $P,Q$.

Both monads preserve fully faithful maps. For a fully faithful
$f$ the ambient unit $X\to f^*f_!X$ is an equivalence by the
coend formula and co-Yoneda. Left Kan extension preserves weighted
colimits and takes representables to representables. Restrict to
the indicated closures, using copresheaves for $Q$.

Both closures are essentially large. At each stage we adjoin
one value of each prescribed colimit and retain all hom objects.
Every small diagram in the union at stage $\kappa$ occurs at an
earlier stage by regularity, since fullness reduces this to the set
of objects in the diagram. At each step there are fewer than $\nu$
choices up to equivalence by inaccessibility of $\nu$.

If $A$ is a small $\V$-category, $PA\simeq[A^\op,\V]$ by the enriched Yoneda presentation
and the change of universe above. In that case $QA$ is essentially
small for every $\alpha\subseteq\Phi$. In fact, the corepresentables
are compact in $\modu(A)$ by compactness of $\one$. Compact modules
are closed under finite colimits, retracts and tensors with $d\in\D$
by Lemma~\ref{lem:commute} and its proof. For a fixed diagram of
compact modules, taking its weighted colimit preserves colimits
in the weight variable and sends $d\otimes J(j,-)$ to the tensor
by $d$ of the $j$th value. Remark~\ref{rem:retract} therefore puts
$(QA)^\op$ inside the essentially small category of compact modules.

\subsection{Large locally small categories}\label{sec:local}

Suppose first that every hom object belongs to $\V$.
We adapt the small support argument of
\cite[Proposition~4.3 and Remark~6.6]{DayLack}.
For a small
full $j:D\hookrightarrow A$ the extension
$j_!:[D^\op,\V]\to\bigP A$ is fully faithful, has image in $PA$
and preserves small weighted colimits. A presheaf in this image
will be said to be supported on $D$. Every object of $PA$ has a
small full support. Indeed, the class of all such objects includes
the representables. For a small diagram take the union of supports
of its objects and the full subcategory on that union. The diagram
factors through its presheaf category by full faithfulness, and
its colimit is still supported there.

In particular, the hom between two such presheaves is computed on
a common small full support and belongs to $\V$. Applying the same
support argument in copresheaves gives local smallness for $QA$.
Between locally small categories, the change of base retains all
enriched functors and transformations, since their structure maps
use the same small hom objects. The ends for the universal property
of a cone of small weight are preserved and reflected by the change
of base. Thus \eqref{eq:adj} restricts to this setting, including on
iteration of the monads.

\begin{proposition}\label{prop:local}
Let $A$ be locally small with the elementary limits. Then $PA$
is closed in $\bigP A$ under all $\Phi$-limits. If $B$ is also
locally small with the elementary limits and $f:A\to B$ preserves
them, then $Pf$ preserves all $\Phi$-limits.
\end{proposition}

\begin{proof}
Take a small diagram of presheaves and a common small full support
$D$. Enlarge $D$ by adding in $A$ a terminal object, pullbacks of
its cospans, and cotensors of its objects by all $d\in\D$.
Iterate countably many times and take the full subcategory on the union. At each step
there is a small set of choices up to equivalence, by local
smallness. Every cospan in the union already occurs at some
stage. The resulting $j:D'\hookrightarrow A$ has the elementary
limits and preserves them.

Lift the entire diagram to $PD'$ by full faithfulness. For any
weight in $\Phi$, take its limit there. Proposition~\ref{prop:lan}
applied to $j$ shows that its image computes the ambient limit in
$\bigP A$. This proves closure. Applying the same proposition to
$fj$, and using $P f\,P j\simeq P(fj)$, proves preservation.
\end{proof}

It does not suffice for $f$ to preserve just the elementary
limits that happen to exist in $A$. For spaces take $A$ discrete
on two objects and $B$ terminal. The unique $f$ preserves every
existing limit. But $Pf:\Spc^2\to\Spc$ takes the terminal object
to a two-point space.

\subsection{Small stages for large hom objects}

A large $\hV$-category may have no small full subcategory containing
even a given pair of objects. We will use stages that need not be
full. The key size bound is that a small-valued module on a small
$D$ is $\kappa$-compact in the enlarged module category. Indeed, in
$\V$ the filtered presentation of Remark~\ref{rem:retract} uses a
small index. Its terms remain compact in the enlargement. Their
colimit is preserved by change of base and is $\kappa$-compact,
since $\kappa$-compact objects are closed under $\kappa$-small
colimits \cite[Corollary~5.3.4.15]{HTT}.

\begin{lemma}[Small stages]\label{lem:stages}
Let $A$ be a large $\hV$-category. There exists a large
$\kappa$-filtered diagram of small $\V$-categories $A_i$ with
colimit $A$ in large enriched categories. For such a presentation
the natural functor
\begin{equation}\label{eq:presstage}
 \colim_i(PA_i)_0\longrightarrow(PA)_0
\end{equation}
is an equivalence of ordinary $\infty$-categories. The transition
functors are left Kan extensions and need not be fully faithful.
\end{lemma}

\begin{proof}
Use the restricted labelled presheaves of Lemma~\ref{lem:seg}.
Their test category is small. Any large presheaf is a
$\kappa$-filtered colimit of small ones by the ordinary presheaf
category-of-elements decomposition, taking subdiagrams of size
$<\kappa$. Indeed, the small simplicial subsets of the indexing nerve
form a $\kappa$-directed poset under inclusion. On each subset
take the colimit of the restricted diagram of representables.
These colimits are small-valued. Their colimit recovers the
original presheaf, since the space of cocones on the union is
the limit of the spaces of compatible cocones on the pieces.
Indeed each simplex belongs to a least such subset
\cite[Corollary~4.2.3.10]{HTT}. Reflect to complete enriched
categories. The reflecting maps use a small set of small
presheaves, namely the Segal maps, the fibre representability tests
for finite colimits of labels, and the completeness map using
the walking equivalence on the unit label. The comparison of reflections
in Section~\ref{sec:big} applies again. The reflection of a small presheaf
is small-valued, with hom objects in $\V$ by the restricted
one-edge description. Reflection preserves the colimit, proving
the first assertion. We may pass to a cofinal $\kappa$-directed poset
\cite[Proposition~5.3.1.16]{HTT}.

Write $u_i:A_i\to A$ and $u_{ik}:A_i\to A_k$. Consider the map
from the left of \eqref{eq:presstage} to the underlying category of
$\bigP A$. For $X\in PA_i$ and $Y\in PA_j$ the presheaves on $A_i$
satisfy
\begin{equation}\label{eq:restrictionstage}
 u_i^*(u_j)_!Y\simeq
 \colim_{k\ge i,j}u_{ik}^*(u_{jk})_!Y
\end{equation}
in $[A_i^\op,\hV]$. At $a\in A_i$, the left side is the coend
of $Y(t)\otimes A(u_i a,u_jt)$ over $t\in A_j$. Apply
Lemma~\ref{lem:seg} to the second factor and commute the colimits.
Applying $\Map(X,-)$ in the enlarged category to
\eqref{eq:restrictionstage}, $\kappa$-compactness and Kan adjunction
give
\[
 \Map_{\bigP A}((u_i)_!X,(u_j)_!Y)\simeq
 \colim_{k\ge i,j}
 \Map_{PA_k}((u_{ik})_!X,(u_{jk})_!Y).
\]
This proves full faithfulness by the mapping space formula for
filtered colimits of categories.

Each extension belongs to $PA$ by generation. The image contains
all representables since every object of $A$ is represented at a stage. It is closed under tensor by each $v\in\V$,
since the extensions preserve such tensors. It is closed under
small conical colimits. In fact, a small diagram in that full image
lifts up to equivalence to some $(PA_i)_0$ by
\cite[Proposition~5.4.1.2]{HTT} in the larger universe. Take its
colimit there and use cocontinuity of $(u_i)_!$. These ordinary
colimits are conical in the enriched presheaf categories.
For a small weighted diagram $(J,W,F:J^\op\to\bigP A)$ valued
in the image, its weighted colimit is the realization of the two-sided bar construction
\cite[Theorem~3.44]{Heine}. Its degree $n$ term is formed from
\[
 W(j_0)\otimes J(j_0,j_1)\otimes\cdots\otimes
 J(j_{n-1},j_n)\otimes F(j_n)
\]
by conical colimits over the small spaces of tuples of objects
of $J$. All coefficients belong to $\V$, even though $F(j_n)$
may have large values. Each term and then the geometric
realization lie in the image by the two closure properties just
proved. Thus the image is closed under all small weighted colimits.
This proves essential surjectivity in \eqref{eq:presstage}.
\end{proof}

\begin{proposition}\label{prop:big}
Proposition~\ref{prop:local} remains true for large $\hV$-categories
with the original small weights.
\end{proposition}

\begin{proof}
For a large $A$ with the elementary limits we first prove ambient
closure of $PA$ under terminal objects, pullbacks and cotensors
by $d\in\D$. Take the relevant ordinary diagram, possibly empty,
and lift it to $PA_i$ by Lemma~\ref{lem:stages}. Factor $u_i$
through the free completion under the elementary weights,
\[
 A_i\longrightarrow D_i=Q_{\mathcal E}A_i
             \xrightarrow{j_i} A .
\]
Here $D_i$ is small, and $j_i$ preserves the elementary limits.
The free completion uses finite colimits and
tensors by compact objects in copresheaves, followed by passage
to the opposite. It is the same completion in the enlargement.
By Proposition~\ref{prop:lan} in the larger universe,
$(j_i)_!:PD_i\to\bigP A$ preserves all limits of weights in
$\Phi$. Explicitly, use the inclusion in the enlarged presheaves
on $D_i$ and then the large Kan extension. The composite lands
in $PA$ by generation. Thus after extending the lifted diagram
to $PD_i$ we can compute its limit there and map it out.
For a functor $f$ as in the proposition use $fj_i$ instead. This
proves both assertions on the elementary operations.

The category $PA$ is closed under retracts in ambient presheaves.
Indeed, it is full and closed under small conical colimits, in
particular the colimits splitting coherent idempotents. A retract
in the ambient category extends to a strong retraction diagram
\cite[Corollary~4.4.5.7 and Proposition~4.4.5.12]{HTT}.
This supplies a coherent idempotent on the object of $PA$
from which the retract is taken. The idempotent
diagram lies in the full subcategory. The two splittings
are equivalent. By Remark~\ref{rem:retract} this gives closure
under all $\Phi$-limits. More explicitly, for a fixed diagram
$X:J\to PA$ the functor $W\mapsto\pair W X$ in ambient presheaves
takes colimits of weights to limits. On $d\otimes J(j,-)$ it
takes the value $X(j)^d$. Finite limits of these values and
their retracts already lie in $PA$. To see preservation, fix a
diagram on a shape $J$. The comparison for its weighted limit is
contravariantly natural in the weight. For
$d\otimes J(j,-)$ it is the comparison for cotensor by $d$ at
the value $j$. For iterated finite colimits of these weights it is
an equivalence by induction using finite-limit preservation.
For retracts it is a retract of an equivalence. Only the ordinary
diagrams for the elementary operations had to be lifted to a stage.
\end{proof}

\subsection{Unit, multiplication and the lifted monad}

Let $\B$ denote the category of large enriched categories in either
size convention. In it write $\Lex_\alpha,\Coc$ for the structured
subcategories with the indicated structure-preserving functors.
Use $m:PP\to P$ and $\ell:QQ\to Q$ for the multiplications.

\begin{theorem}[Distributivity]\label{thm:dist}
For $\mathcal E\subseteq\alpha\subseteq\Phi$ the monad $P$ restricts
to a monad $\barP$ on $\Lex_\alpha$. In particular, it restricts to $\Lex_\Omega$.
\end{theorem}

\begin{proof}
Propositions~\ref{prop:local} and \ref{prop:big} give the restriction
on objects and functors. The Yoneda map $y_A$ preserves all existing
weighted limits by representability. Multiplication is restriction along the Yoneda embedding,
\begin{equation}\label{eq:multpoint}
 (m_A Z)(a)\simeq Z(y_A a),\qquad Z\in P(PA).
\end{equation}
Both sides are cocontinuous in $Z$ and agree on representables
by enriched Yoneda. Equivalently, restriction along $y_A^\op$
takes the representable at $X\in PA$ to $X$, hence takes small
presheaves into $PA$. For an $\alpha$-lex $A$, the limits in
$P(PA)$ and $PA$ in question are computed ambiently. Restriction
therefore preserves them.

For coherence, consider the monoidal subcategory of $\End(\B)$ of
functors taking $\Lex_\alpha$ to itself and transformations whose
components on $\Lex_\alpha$ belong to $\Lex_\alpha$. This is closed
under composition and tensor. The arrow condition retains full
components of mapping spaces. The unit and multiplication of $P$
belong to it, hence so do all arities of its associative algebra
section. All higher simplices with these edges are retained.
Restriction of the section gives the claimed monad.
\end{proof}

\subsection{Which weights are preserved?}

We now determine the weights for which preservation is
automatic. We can impose even the strongest of our hypotheses on
the test functors without changing the answer.

\begin{theorem}\label{thm:sharp}
Fix any scale $\mathcal E\subseteq\alpha\subseteq\Phi$.
For a small weight $(J,W)$ the following are equivalent.
\begin{enumerate}
\item $W$ is compact in $\modu(J)$.
\item The enriched limit $\pair W-:[J,\V]\to\V$ commutes with
small filtered colimits.
\item For every fully faithful $\alpha$-lex $f:A\to B$ between small
$\alpha$-lex categories, $Pf$ preserves limits of weight $W$.
\end{enumerate}
\end{theorem}

\begin{proof}
Lemma~\ref{lem:commute} gives (1) $\Rightarrow$ (2). Applying
$\Gamma$ in (2) gives (1), since $\one$ is compact and
$\Gamma\pair W-\simeq\Map_{\modu(J)}(W,-)$.
Proposition~\ref{prop:lan} gives (1) $\Rightarrow$ (3).

To prove (3) $\Rightarrow$ (2), we realize an arbitrary filtered
colimit as one value of a Kan extension. Let $I$ be a small
filtered category. Take the free enrichment $K=\V[I^\op]$ and
the fully faithful unit
\[
                  u:K\longrightarrow A=Q_\Phi K .
\]
The category $A$ is essentially small by the size calculation
following \eqref{eq:adj}. Write $u_i$ for the image of $i$.
The module
\[
               F=\colim_{i\in I} A(u_i,-)
\]
preserves all $\Phi$-limits by Theorem~\ref{thm:flat}.

We need a fully faithful $f:A\to B$ and a point $b$ for which
$B(b,f-)\simeq F$. Let $C$ be the opposite of the full enriched
subcategory of $[A,\V]$ on $F$ and the corepresentables.
The map $g:A\to C$ sending $a$ to $h^a$ is fully faithful.
For each $H\in C$ the functor $C(H,g-)$ identifies with $H$
by Yoneda, so it preserves $\Phi$-limits. Hence $g$ takes every
$\Phi$-limit cone to a limit cone in $C$. Embed $C$ into $PC$
by Yoneda and close its image under elementary limits and
retracts. This gives an essentially small full subcategory $B$.
Indeed $C$ is small up to equivalence by the small end formula.
In the countable iteration of Section~\ref{sec:local}, also
adjoin all retracts at each step. They form a small set up to
equivalence, since $PC$ is locally small and a retract is
determined by its idempotent in the homotopy category.
By Remark~\ref{rem:retract}, $B$ is closed under $\Phi$-limits.
Take $f=y_Cg$ with this codomain and $b=y_CF$. Then $f$ has
the properties in (3) even for $\alpha=\Phi$. Formula \eqref{eq:first}
gives an equivalence of enriched functors of $X$
\begin{equation}\label{eq:witness}
             (Pf)(X)(b)\simeq X\otimes_A F
                   \simeq\colim_{i\in I} X(u_i).
\end{equation}

In fact the maps $h^{u_i}\to F$ give a single cocone from the
evaluations at $u_i$ to evaluation of $Pf$ at $b$, as in
Corollary~\ref{cor:tensor}.

Now take any $I$-diagram $H_i$ in $\modu(J)$. Free enrichment and
currying identify it with an enriched diagram $J\to PK$, since
$K^\op\simeq\V[I]$. Postcompose with $Pu$ to obtain $X:J\to PA$.
As $u$ is fully faithful, restriction recovers the given diagram,
so $X(-)(u_i)\simeq H_i$ compatibly in $i$. Apply (3) to $X$ and
evaluate at $b$. Since limits in both presheaf categories are
pointwise, \eqref{eq:witness} identifies the comparison with
\[
             \colim_i\pair W{H_i}\longrightarrow
                     \pair W{\colim_i H_i}.
\]
This proves (2).
\end{proof}

Thus every weight outside $\Phi$ fails for some fully faithful
$f$ preserving all $\Phi$-limits. This does not exclude a
larger distributive scale, since enlarging a scale also strengthens
the hypotheses on $A,B$ and $f$.

\section{The free logos and the crossing}\label{sec:comparison}

Write $\Log_\alpha$ for the category of $\alpha$-logoi and geometric
functors. We can now compute the free object directly. If
$A\in\Lex_\alpha$, Theorem~\ref{thm:dist} makes $PA$ an
$\alpha$-logos, since $e_{PA}=m_A$. For an $\alpha$-lex
$g:A\to E$ with $E\in\Log_\alpha$, the cocontinuous extension
$e_E\,P g$ is geometric. Conversely, a geometric functor restricts
along $y_A$ to an $\alpha$-lex functor. Restricting the equivalences
of functor categories in \eqref{eq:adj} gives
\begin{equation}\label{eq:geom}
 \EFun^\geo(PA,E)\simeq\EFun^{\alpha\text{-}\lex}(A,E),
 \qquad \EFun^\geo(PQC,E)\simeq\EFun(C,E).
\end{equation}

\paragraph{Comparison with the space-valued construction.}
Take $\V=\Spc_\U$ and $\hV=\Spc_\Universe$. This is the setting
of Parts~I--III, with $\Universe$ denoting their outer universe.
Let $E$ be a $\Universe$-small category with finite limits and
$\U$-small colimits.
Its image under Yoneda in ambient presheaves is closed under finite
limits and under retracts, the latter by idempotent completeness
\cite[Corollary~4.4.5.16]{HTT}. A compact space is a retract of the
homotopy type of a finite simplicial set
\cite[Proposition~5.3.4.17]{HTT}. Cotensoring with it gives a
retract of a finite limit of a constant diagram, so the image is
closed under compact cotensors. Remark~\ref{rem:retract} now gives
closure under all $\Phi$-limits. A lex functor between such
categories preserves these limits by the argument on comparisons
in Proposition~\ref{prop:big}.

Both $E$ and $PE$ have finite limits and small colimits.
Consequently, the condition on $e_E$ is ordinary left exactness,
or equivalently descent by
\cite[Proposition~7.1]{Previous}. Thus \eqref{eq:geom} recovers the
free logos of \cite[Proposition~7.1]{First}. Writing $L$ for free
finite-limit completion and $\mathsf h(C)$ for the unmarked horizontal
array of a $\Universe$-small quasicategory presenting $C$, we obtain
\[
       P Q_\alpha C\simeq PLC\simeq
                   \operatorname{Syn}(\mathsf h(C))
\]
under $C$. The last equivalence follows from the classification of
models in \cite[Proposition~4.4 and Theorem~5.1]{Second}, as in
\cite[Section~2.3]{Previous}. This identifies the free logoi.
It requires no identification of $Q_\alpha C$ with $LC$ before
cocompletion.

\subsection{The comparison from free extension}

For general $\V$, the second equivalence in \eqref{eq:geom} gives
the free object without specifying how to interchange the operations.
In the extension proposed in \cite[p.~2291]{AJ} we take the
unit of $Q$ at $PC$, correcting the source of the unit there
since the functor being extended is $P i_C$. This gives
\begin{equation}\label{eq:formula}
 \lambda_C:QPC\xrightarrow{Q(Pi_C)}QPQC
                  \xrightarrow{a_{PQC}}PQC .
\end{equation}
Since $PQ$ takes values in $\Lex_\alpha$, this map is natural in
$C$. It is the $\alpha$-lex extension of $P i_C$ along $i_{PC}$.
For $(J,W)\in\alpha$, $X:J\to PC$ and $z\in QC$, formula
\eqref{eq:first} gives
\[
 \lambda_C\bigl(\pair W{i_{PC}X}\bigr)(z)
 \simeq
 \left\{W,\ j\longmapsto
  \int^{c\in C} X(j)(c)\otimes QC(z,i_Cc)\right\}.
\]
The coend is taken in the ambient universe. The preceding results
ensure that the answer lies in the relative presheaf category.

\begin{lemma}\label{lem:four}
The following equivalences give the four comparisons of Beck \cite{Beck}.
\begin{equation}\label{eq:beck}
\begin{aligned}
 \lambda\circ iP&\simeq P i,&
 \lambda\circ Qy&\simeq yQ,\\
 \lambda\circ\ell P&\simeq P\ell\circ\lambda Q\circ Q\lambda,&
 \lambda\circ Qm&\simeq mQ\circ P\lambda\circ\lambda P.
\end{aligned}
\end{equation}
The transported $Q$-action on $PA$ for $A\in\Lex_\alpha$ is
$P a_A\,\lambda_A\simeq a_{PA}$.
\end{lemma}

\begin{proof}
The first relation is the defining restriction. In each other pair
both maps are $\alpha$-lex by Theorem~\ref{thm:dist} and the free
adjunction. Restriction along $i_C$ in the second pair gives
$P i_C\,y_C\simeq y_{QC}i_C$. Restriction along $i_{QPC}$ in the
third gives $\lambda_C$ on the left and
$P\ell_C\,P i_{QC}\,\lambda_C$ on the right. Restriction along
$i_{PPC}$ in the fourth gives $P i_C\,m_C$ on the left and
$m_{QC}\,P\lambda_C\,P i_{PC}\simeq m_{QC}\,PP i_C$ on the right.
The unit laws and naturality identify the restrictions. The
comparisons lift naturally as $C$ varies. Indeed, the target
words are diagrams $\B\to\Lex_\alpha$, and the unit and counit
of the free adjunction induce an adjunction on diagram categories
by pointwise application. For the last assertion, both maps are
$\alpha$-lex and their restrictions along $i_{PA}$ agree since
$P a_A\,P i_A\simeq\id$.
\end{proof}

\subsection{Why the crossing is forced}

The formula for $\lambda$ uses exactness. To prove uniqueness we
must recover exactness from the relations. The ordinary argument
of \cite[Lemma~6.1 and Proposition~6.2]{Previous} uses mapping
spaces. In the enriched case one has to recover the entire hom
object.

\begin{lemma}\label{lem:rigidity}
Suppose $\delta:QP\to PQ$ satisfies the two equivalences
\[
       \delta\,iP\simeq Pi,\qquad
       \delta\,\ell P\simeq P\ell\,\delta Q\,Q\delta .
\]
Then each $\delta_C$ is $\alpha$-lex. With the first equivalence
specified and the second required only to exist, the space of
such pairs is contractible.
\end{lemma}

\begin{proof}
For $D\in\Lex_\alpha$ we have an enriched adjunction
$i_D\dashv a_D$. Indeed, applying $a_D$ gives
\[
 QD(i_Dd,z)\longrightarrow D(d,a_Dz).
\]
It is an equivalence on the generators by full faithfulness and
both sides preserve $\alpha$-limits in $z$. The generators yield
all objects under these limits.

Now suppose $A\in\Lex_\alpha$ and $b:QA\to A$ is enriched with
$b i_A\simeq\id$ and $bQb\simeq b\ell_A$. Under
$i_{QA}\dashv\ell_A$ transpose $\id_{QA}\simeq\ell_A Q i_A$ to
$\theta:i_{QA}\to Q i_A$. Then $\ell_A\theta$ is invertible by
full faithfulness of $i_{QA}$. So is $\theta i_A$, since both
endpoints lie in the image of $i_{QA}$. Form
\[
 v:i_A b\simeq Qb\, i_{QA}\xrightarrow{Qb\,\theta}
                         Qb\,Q i_A\simeq\id_{QA}.
\]
Here $\theta$ and $v$ are transformations in enriched functor
categories. The notation $Qb\,\theta$ means postcomposition
with $Qb$, so $Q$ need only act on functors and equivalences.
Thus $v i_A$ is invertible. Also $bv$ is invertible by naturality
of $bQb\simeq b\ell_A$ at $\theta$.

For $d\in A$ and $z\in QA$ consider the map induced by $b$,
\[
             QA(i_A d,z)\longrightarrow A(b i_A d,b z).
\]
Composition in $QA$ gives a map back by
$g\mapsto v_z\,i_A(g)\,v_{i_A d}^{-1}$. These are morphisms of
hom objects. The composite on the first object is the identity
up to homotopy by enriched naturality of $v$. On the second it
is an equivalence, since $b i_A$ is fully faithful and $bv$ is
invertible. Thus the map induced by $b$ is an equivalence. It is
enriched natural in both entries, so $i_A\dashv b$ and $b$
preserves $\alpha$-limits.

Apply this argument with $A=PQC$ and
$b=P\ell_C\,\delta_{QC}$. The first comparison gives
$b i_A\simeq\id$. The second comparison, associativity of $\ell$
and naturality of $\delta$ give
\[
\begin{aligned}
 b\ell_A &\simeq P(\ell_C\,\ell_{QC})\,\delta_{QQC}\,Q\delta_{QC}\\
         &\simeq P(\ell_C\,Q\ell_C)\,\delta_{QQC}\,Q\delta_{QC}
          \simeq bQb .
\end{aligned}
\]
Finally $b\,Q(P i_C)\simeq P(\ell_C\,Q i_C)\,\delta_C\simeq\delta_C$.
This proves exactness. By the diagram adjunction of
Lemma~\ref{lem:four}, the space of exact extensions with their
restriction equivalences is contractible. It contains $\lambda$,
so the second comparison holds throughout this space.
\end{proof}

\section{Coherence with a specified unit}\label{sec:coherence}

We first realize the crossing with witnesses for \eqref{eq:beck}
compatible with all multiplications and unit insertions. We then
fix only the two monads and prove uniqueness in the word model.
In the space-valued construction, the induction starts by computing
the endomorphism space of the identity functor on categories
\cite[Proposition~4.5]{Previous}. We can avoid computing the
corresponding space for enriched categories. We remember the map
from the identity functor to the evaluation of each word. This
makes the empty word initial in the target of the construction.

\subsection{Words and points}

Let $\W$ be the strict monoidal category of words in $Q,P$ with
concatenation. An arrow $f:w\to v$ is a colour-preserving function
on positions, weakly increasing within either colour and preserving
the strict order of every $P$ preceding a $Q$. Composition is
composition of functions. It has the two monoids $Q,P$ and the
crossing $QP\to PQ$. This is the shuffle category of
Nikoli\'c \cite[Appendix~A.2]{Nikolic} in the conventions of
\cite[Section~4]{Previous}. The presentation is proved in
\cite[Lemma~4.1]{Previous}, with $L$ renamed $Q$. In fact, sorting
the inputs by output position uses only adjacent exchanges $QP\to PQ$.
One then multiplies each fibre in order and inserts a unit at every
unused position. The monoid relations and \eqref{eq:beck}, read as
equalities of formal arrows, identify every expression with this
normal form.

Write $\End(\B)=\Fun(\B,\B)$ for the ordinary monoidal
$\infty$-category of endofunctors with composition, and set
$\mathcal T=\End(\B)_{\id_\B/}$. An object of $\mathcal T$ is an endofunctor $F$ with a point
$p_F:\id_\B\to F$. Tensoring arrows in $\End(\B)$ and fixing their
sources at the unit makes $\mathcal T$ monoidal. In other words,
we take the monoidal pullback
\[
 \mathcal T\simeq \mathbf{1}\times_{\End(\B)}
                    \Fun([1],\End(\B))
\]
along source evaluation, using pointwise tensor on arrows.
Here $\mathbf{1}$ denotes the terminal monoidal category and
its map selects $\id_\B$.
Explicitly, the point of $FG$ has the two descriptions
\[
 p_{FG}\simeq (p_F G)\circ p_G \simeq (F p_G)\circ p_F,
\]
with the comparison of composites supplied by the arrow tensor.
The tensor unit $(\id,\id)$ is initial in $\mathcal T$. Each unital monad determines
a monoid here by pointing it with its unit. Indeed, a
unital associative algebra determines a strong monoidal functor
from finite ordinals, including the empty one, under ordinal sum,
by the nonsymmetric envelope property \cite[Corollary~A.1.4]{GH}.
The unique arrows from the empty ordinal give a monoidal
transformation from the constant tensor unit to this functor.
This is precisely a lift to the pointed category.

For every word $w$ let $E_w$ be its evaluation in $\mathcal T$,
in composition order, so the leftmost letter acts last. Use the
pointed tensor unit for the empty word. For a subset
$I$ of its positions write $w_I$ for the subword and
$j_I^w:E_{w_I}\to E_w$ for insertion of the missing units.
Each insertion is objectwise fully faithful after forgetting
points. Consequently, postcomposition with $j_I^w$ is an embedding
of mapping spaces onto a union of components. In fact, for a
fully faithful enriched functor $Y\to Z$, the map on spaces of
functors from any $X$ is such an embedding, by factorization
through the full image. Apply the end formula for natural
transformations and then take homotopy fibres imposing the point.
Explicitly, for points $p_F,p_G$ the mapping space used here is
\[
 \Map_{\mathcal T}(F,G)\simeq
 \Nat(F,G)\times_{\Nat(\id,G)}\{p_G\},
\]
where $\Nat$ denotes the unpointed mapping space and the map
from the first factor is $T\mapsto T p_F$.
In particular, if a pointed map factors through an insertion after
forgetting points, its chosen point compatibility lifts uniquely
up to contractible choice. The path expressing that compatibility
lies between maps in the image of the same embedding on maps from
$\id$.

For $f:w\to v$ in $\W$, let $\Adm(f)$ consist of pointed transformations
$T:E_w\to E_v$ with the following tests for each subset $I$.
\begin{equation}\label{eq:adm}
 T j_I^w\simeq j_{f(I)}^v T_I,\qquad
 T_I:E_{w_I}\longrightarrow E_{v_{f(I)}}.
\end{equation}
If $w_I$ starts with $Q$ the components of $T_I$ must be
$\alpha$-lex. If it starts with $P$ they must be cocontinuous.
For the empty subset the map on the empty word is the unique
pointed endomorphism up to contractible choice.
We call these transformations admissible. The tests specify
unions of components. Indeed, once a
factorization exists, its space of choices with comparison is
contractible by the mapping-space embedding above. For $K\subseteq I$
the composite $T_I j_K^{w_I}$ factors through the insertion
into $v_{f(I)}$ of the letters $f(K)$, because both maps become
identified by \eqref{eq:adm} after the fully faithful insertion
$j_{f(I)}^v$. Thus each $T_I$ is admissible for the induced
surjection onto its image. Taking $I$ to be the entire word and
cancelling this last insertion in every other test gives
\begin{equation}\label{eq:red}
 \Adm(w\to v_{f(w)})\simeq\Adm(f).
\end{equation}

\begin{lemma}\label{lem:closure}
Admissible transformations are closed under composition and tensor,
and $\Adm(f)$ is nonempty for every $f$.
\end{lemma}

\begin{proof}
For a surjection of words, an initial $P$ maps to the first position.
A word containing $Q$ takes values in $\Lex_\alpha$ and has
$\alpha$-lex transition maps, by Theorem~\ref{thm:dist}. If it
also starts with $P$, its values are $\alpha$-logoi.

We claim that on a surjection with $Q$ anywhere in its source an
admissible transformation is $\alpha$-lex. Use induction on the
number of initial $P$'s. When that number is zero this is the
full-subset test. Otherwise delete the first $P$ in the source.
Its remaining image is either the whole target or the target
without the first $P$. The map to this image is $\alpha$-lex by
induction. Reinsertion, if needed, is the outer Yoneda embedding
on an $\alpha$-lex category. Thus restriction to the outer unit
is $\alpha$-lex. The full transformation is cocontinuous with
$\alpha$-logos target, so \eqref{eq:geom} proves the claim.

On a subset $I$ the factor on the image for a composite $ST$ is
$S_{f(I)}T_I$. For a first $P$ both maps are cocontinuous.
For a first $Q$ the second map is $\alpha$-lex by the claim,
as is the first by definition. For tensor products it suffices
to whisker by identities. With an extra word $b$ and retained
subset $J$ of it, the two possible restrictions to images are
$T_I E_{b_J}$ and $E_{b_J}T_I$ by naturality of insertions.
The first nonempty block supplies the required preservation, since
$Q$ sends any functor to an $\alpha$-lex map and $P$ sends any
functor to a cocontinuous map. An empty block contributes an identity.

Units, identities and multiplications pass the tests by the
unit laws and free evaluation. For the crossing the point is the
composite identification
\[
        \lambda\circ iP\circ y\simeq P i\circ y\simeq yQ\circ i .
\]
The full test uses exactness, and the singleton tests use the first
line of \eqref{eq:beck}. The factorization property above lifts
these tests to pointed maps, including the prescribed comparison at
the empty subset. Generation in $\W$ proves the result.
\end{proof}

\begin{proposition}\label{prop:adm}
For every arrow $f$ of $\W$ the space $\Adm(f)$ is contractible.
\end{proposition}
\begin{proof}
Induct on source length and reduce to surjections by \eqref{eq:red}.
In length zero use initiality of the pointed tensor unit.
Otherwise put $w=Rw'$ with first letter $R$. The target $E_v$
carries the $R$-structure functorially, since it starts with $P$
if $R=P$ and contains $Q$ if $R=Q$. Restriction along the outer
unit gives an equivalence
\[
 \Map_{\mathcal T}^{R\text{-}\mathrm{pres}}(E_w,E_v)
 \simeq\Map_{\mathcal T}(E_{w'},E_v).
\]
Here the superscript requires $\alpha$-lex components for $R=Q$
and cocontinuous components for $R=P$. First apply the free
adjunction \eqref{eq:adj} to diagrams indexed by $\B$. The allowed
components form the mapping space in the structured category of
diagrams, since the structure tests select whole components.
The resulting unpointed equivalence lies over $\Nat(\id,E_v)$.
Indeed, writing $\eta^Q=i$ and $\eta^P=y$, we have
\[
       (T\eta^R_{E_{w'}})p_{E_{w'}}\simeq Tp_{E_w}.
\]
Taking the fibre over $p_{E_v}$ gives the displayed equivalence.
This retains the homotopy expressing preservation of the point.

The tests on subsets omitting the first letter say precisely that
the restriction belongs to $\Adm(f|_{w'}:w'\to v)$, with the
target kept fixed. By induction the inverse image is contractible.
The remaining tests pick out a union of components. That union is
nonempty by Lemma~\ref{lem:closure}, so it is the whole space.
\end{proof}

\subsection{Realization and the Gray tensor product}

\begin{theorem}\label{thm:coherent}
There is a strong monoidal $\infty$-functor
$N\W\to\End(\B)$ realizing the two specified monads and
\eqref{eq:formula}. Restriction of strong monoidal realizations to the two
pure axes has contractible homotopy fibre over $(Q,P)$.
The realization also supplies a law in the Gray tensor sense.
\end{theorem}

\begin{proof}
Put $S=N(\Delta^\op)$, $D=(N\W)^\otimes$ and
$E=\mathcal T^\otimes$. Here $D$ is the nerve of the ordinary
category of operators of $\W$. Write $R^\otimes\subseteq D$ for
the operators whose block maps are identities, so $R$ is the
discrete monoidal category of words. Choose the evaluation on $R$
as a strong monoidal functor with the prescribed pointed values
on $P,Q$. In fact, $R$ is the envelope of the two colours with
only identity unary operations. By \cite[Corollary~A.1.4]{GH}
evaluation on the letters identifies the space of such functors
before fixing the letters with $(\mathcal T^\simeq)^2$.
For each tuple of words use the actual vertex of $E$ selected
by this functor, with its resulting tensor identifications.

Over $S$, retain in $D\times_S E$ the vertices consisting of a
tuple of words paired with its tuple of evaluations. An operator
over the opposite of $[m]\to[n]$ has $m$ successive input blocks,
possibly empty. For each formal map $f_j$ from a block word to
an output, require the corresponding map in $\mathcal T$, after
tensor transport, to lie in $\Adm(f_j)$. Keep all simplices on
these vertices and edges. This gives a subcategory $\A^\otimes$,
since substitution composes a tensor of block maps with another
block map, and Lemma~\ref{lem:closure} applies.

Projection $\pi:\A^\otimes\to D$ is bijective on vertices. Over
each operator its mapping space fibre is $\prod_j\Adm(f_j)$.
Indeed, the mapping spaces of $D$ and $S$ are discrete. First
precompose with the chosen cocartesian transport, then use the
product description of the target fibre of $E$. It is contractible
by Proposition~\ref{prop:adm}, even for $m=0$. Thus $\pi$ is an
equivalence. It is also an inner fibration, since any inner horn
filler in $\A^\otimes$ projects to the prescribed simplex of the
ordinary nerve $D$, which is determined by its spine. Isomorphisms
of words are identities by the order conditions in both directions.
It follows that $D$ has only identity equivalences. They lift, so
$\pi$ is a categorical fibration \cite[Corollary~2.4.6.5]{HTT}
and hence a trivial fibration.

We explain how to keep both monads fixed, as in
\cite[Sections~4.3--4.4]{Previous}. For an inclusion $K\subseteq H$
over $S$, restriction gives a Kan fibration
\[
        \Fun_{/S}(H,E)^\simeq\longrightarrow
        \Fun_{/S}(K,E)^\simeq .
\]
Indeed, $E\to S$ is cocartesian and hence a categorical fibration.
By cartesian closedness of the Joyal model structure,
$E^H\to E^K\times_{S^K}S^H$ is a categorical fibration. Pull
back at $H\to S$ and take cores
\cite[Theorem~1.9 and Proposition~1.16]{JT}. Preservation of
cocartesian arrows is invariant under equivalence.

On each pure colour, the restriction of its pointed monad to the
discrete powers is equivalent to the chosen tensor evaluation
by freeness. Lift this equivalence along restriction, keeping the
identity identification on the generator. The resulting diagram
agrees with the prescribed transports. We use this normalized
representative of the same coherent monad. Its operations agree up to
homotopy with those of the given monad, since the comparison on
powers is determined by the one on the generator. They are
admissible by Lemma~\ref{lem:closure}. The two pure diagrams now
agree on their intersection, including the empty word. Together
with the transports on $R^\otimes$ and the pointed crossing of
\eqref{eq:formula} they give a section on a subcomplex $K$ of $D$.

This section extends over $D$ in a contractible space of ways.
For parameter simplices the boundary lifting problem is the lifting
problem for $\pi$ against the monomorphism
\begin{equation}\label{eq:relative}
 (D\times\partial\Delta^q)\cup_{K\times\partial\Delta^q}
 (K\times\Delta^q)\hookrightarrow D\times\Delta^q .
\end{equation}
Every cocartesian arrow of $D$ belongs to $R^\otimes$. Projecting
a section to $E$ therefore gives a strong monoidal functor.
Forgetting the points gives the required realization.

To compare the resulting paths with Lemma~\ref{lem:four}, use
the first restriction $\lambda\,iP\simeq Pi$ in the pointing of
$\lambda$. Its composite with $y$ is the chosen point comparison,
so this restriction lifts to a pointed path. For the other three
relations take the restrictions in that lemma in the pointed
category. They use this first path, naturality and the unit laws
of the pointed monads. Extend them by the first-letter equivalence
in Proposition~\ref{prop:adm}. Each extended path has admissible
endpoints and therefore lies in the corresponding $\Adm(f)$.
Contractibility identifies it relative to its endpoints with the
path supplied by the section. This construction makes no claim
about independently prescribed unpointed homotopies.

\paragraph{Uniqueness with the axes fixed.}
Write $\W_Q,\W_P$ for the two pure subcategories. For a monoidal
target $\mathcal M$ write $\mathcal F_{\mathcal M}(U)$ for the
space of strong monoidal functors $NU\to\mathcal M$. We compute
the homotopy fibre of
\[
 \mathcal F_{\mathcal M}(\W)\longrightarrow
 \mathcal F_{\mathcal M}(\W_Q)\times\mathcal F_{\mathcal M}(\W_P)
\]
first for $\mathcal M=\mathcal T$ at the canonically pointed
monads. Put $R_Q,R_P$ for the discrete powers of the two letters.
The corresponding restriction on $R$ to the pair $R_Q,R_P$ is
an equivalence by freeness. Taking fibres over the chosen tensor
transports on both sides thus leaves the homotopy fibre in question
unchanged, as in \cite[Theorem~6.3]{Previous}. Indeed, writing
$X\to Y$ for restriction to the axes and $X_0,Y_0$ for the two
fibres fixing transports, we have $X_0\simeq X\times_Y Y_0$.

The restriction fibrations above now allow strict fibres. Indeed,
put $D_U=(NU)^\otimes$ and take
\[
 K_0=R^\otimes\cup D_{\W_Q}\cup D_{\W_P}\subset D .
\]
The two pure diagrams intersect on operators between tuples of
empty words, all in $R^\otimes$. With the transports fixed they
therefore glue strictly. Restriction to $K_0$ and pullback at the
given transports give a Kan fibration on cores, so we need only
consider extensions relative to $K_0$. The crossing is free to vary on this subcomplex.

Every such extension has admissible crossing. The two monad
relations for $Q$ imply the full test by Lemma~\ref{lem:rigidity}.
The two unit relations give the singleton tests and the point
gives the empty test. The operations on the axes were already
admissible. Factoring operators into cocartesian transport and
vertical maps, Lemma~\ref{lem:closure} now gives admissibility
on every edge.

Here tensoring a tuple of vertical maps is detected by
the square for active transport in the operator category.
Both composites lie over the same base arrow. Precomposition
with the source transport is an equivalence from the mapping
space in the target fibre to the mapping space over that arrow.
Thus the image of a tensor product is homotopic to the tensor
of the images, including for an empty block.

In a family over $\Delta^q$, all parameter edges at fixed vertices
are identities since $K_0$ contains every vertex. A mixed edge is
homotopic to a composite of such an identity with an edge at a
parameter vertex. Hence the whole family lifts to $\A^\otimes$
over $D$. Conversely a relative family of sections takes parameter
edges to pointwise identities, hence lies in the core. Thus we
have exactly the section space relative to $K_0$, contractible by
\eqref{eq:relative}.

Finally put $\mathcal M=\End(\B)$. For each of
$U=\W,\W_Q,\W_P$ the empty word is initial. The assignment
$w\mapsto(\varnothing\to w)$ is strong monoidal into the arrow
category and commutes with the two axis inclusions. Applying a
strong monoidal $F:NU\to\mathcal M$ gives a diagram of arrows
with target $F$. The source factors through $\mathbf{1}$. Since
$\mathbf{1}$ is free monoidal on no letters,
$\mathcal F_{\mathcal M}(\mathbf{1})\simeq *$ by the same envelope
property. Hence the source identifies with the constant unit
coherently in $F$ and compatibly with both restrictions. The
monoidal pullback defining $\mathcal T$ gives a section of
forgetting points on this entire restriction diagram. It takes
the two monads to their canonical pointings, so it induces a
section on the corresponding homotopy fibres.
The unpointed homotopy fibre is therefore a retract of
the contractible pointed one. This proves the uniqueness assertion
for the shuffle category.

\paragraph{The Gray tensor formulation.}

To compare with \cite[Remark~3.9 and Definition 3.32]{Kos}, let
$\Mnd$ be the one-object $2$-category whose endomorphisms are
finite ordinals under ordinal sum, including the empty ordinal.
Write $B\W$ for the one-object $2$-category with hom $\W$.
Both are gaunt, since no nonidentity cell is invertible. From the directed strict Gray product there is
a functor $\Mnd\otimes_G\Mnd\to B\W$, taking the two axes to the
pure colours and each interchanger to a block crossing
$Q^rP^s\to P^sQ^r$. In the oplax convention
the source path traverses $P$ first and then $Q$. The target
traverses $Q$ first and then $P$.
Block crossings respect composition by concatenation, and
naturality holds since the two sides have identical functions on
positions of each colour.

The inclusion $J$ of gaunt $2$-categories has a strong monoidal
left adjoint for the directed Gray products by
\cite[Construction~2.8 and Corollary 2.17]{LR}. Its lax monoidal
structure gives the first map in
\[
 J\Mnd\otimes J\Mnd\longrightarrow J(\Mnd\otimes_G\Mnd)
 \longrightarrow J(B\W)\longrightarrow\mathsf{CAT}_\oo.
\]
The comparison preserves axes and the elementary interchanger by
agreement on cells \cite[Construction~2.14 and Theorem~2.16]{LR}.
For the last map let $X_\bullet$ be the category-valued Segal
diagram of $\mathsf{CAT}_\oo$ in a universe containing $\B$.
Fixing the vertices gives
\[
 X_{\B,\bullet}=X_\bullet\times_{\operatorname{cosk}_0(X_0)}
                       \operatorname{cosk}_0(\{\B\}).
\]
The monoidal realization gives maps
$(N\W)^n\to\End(\B)^n$ compatible with composition in word
order. Reverse the order on $\Delta^\op$ in both diagrams to
list arrows chronologically. The target now identifies with
$X_{\B,\bullet}$ by the Segal condition. Project to $X_\bullet$
as in \cite[Section~4.5]{Previous}. This gives the Gray law
with the required restrictions. We claim uniqueness only in
the shuffle model.

The composite of \cite[Remark~3.33]{Kos} uses each axis once.
Its order is forced already in $\W$. No multiplication
$(QP)^2\to QP$ exists because the middle $P$ precedes a $Q$.
For $PQ$ the map $(PQ)^n\to PQ$ is unique for every $n$,
including zero. We use this monoid below.
\end{proof}

\begin{remark}[Naturality in enriched transformations]
The same construction can be made in an auxiliary universe with
the entire categories of enriched functors as homs. Choose
this universe so that the indexing category $\B$ is small there. Use the $\mathsf{Cat}_\infty$-enrichment
of $\B$ with hom $\EFun(A,B)$, using $\hV$ in the large
convention \cite[Remarks~2.136 and 2.140]{BiEnr}.
Composition is induced by evaluation in the enriched functor
category \cite[Theorem~4.102]{BiEnr}. Give the structured categories the full
subcategories on the allowed functors as homs. Use the underlying
monoidal $\infty$-category of $\mathsf{Cat}_\infty$-enriched
endofunctors and enriched natural transformations in the preceding
construction. The equivalences of functor categories in
\eqref{eq:adj} are induced by precomposition. They are therefore
enriched natural in the target, with pointwise equivalences given
by \cite[Corollary~3.101]{Heine}. Enriched Yoneda in that variable
then supplies the free functor and its functoriality in the source.
The same reasoning applies to \eqref{eq:geom} by restriction to
full subcategories.

The two mapping-space arguments needed above persist. A fully
faithful insertion induces fully faithful functors on all hom
categories out of a fixed source. By \cite[Theorem~4.119]{BiEnr}, the hom category between
enriched diagrams $F,G$ on $\B$ is the enriched end of
$(A,B)\mapsto\EFun(FA,GB)$. It can be computed by the dual
bar construction, as a limit of categories of functors into these
homs. Apply \cite[Theorem~3.44]{Heine} in the opposite of
$\mathsf{Cat}_\infty$, with tensors given by cotensors in
$\mathsf{Cat}_\infty$. Cotensoring by a category and taking limits preserve fully
faithful functors, so on cores we again obtain embeddings onto
unions of components. For the first-letter restriction in
Proposition~\ref{prop:adm}, the enriched adjunction on diagram
categories is obtained by applying the unit and counit pointwise.
The full subcategories defining the allowed homs retain every
transformation between allowed functors. Taking cores and the
pointed fibres gives the restriction equivalence used there.
More explicitly, in the end computing maps between structured
diagrams, the allowed functors form full subcategories at each
entry. If all components of a transformation preserve structure,
their whiskerings by transition functors also do. Hence the
transformation and its coherences factor through this end.
This justifies the restriction to structure-preserving components
before applying the first-letter adjunction. The construction
therefore gives comparisons natural also with respect to
noninvertible enriched transformations between functors.

Restriction to the cores of the hom categories takes an enriched
transformation to an ordinary one and respects composition.
Choose the two monads, tensor transports and crossing on the
subcomplex $K$ of Theorem~\ref{thm:coherent} by this restriction.
The enriched realization then gives an ordinary admissible section
extending the same data on $K$. Contractibility of the space of
such extensions identifies its underlying realization with the
one above.
The algebra comparison below uses only the underlying
$\infty$-categories.
\end{remark}

\subsection{Identifying the composite}

\begin{proposition}\label{prop:composite}
The realization of the monoid $PQ$ is equivalent to the monad $M$ of the free
$\alpha$-logos adjunction \eqref{eq:geom}. Its operations are
represented in arities zero and two by
\begin{equation}\label{eq:mul}
 \id\xrightarrow{i}Q\xrightarrow{yQ}PQ,\qquad
 PQPQ\xrightarrow{P\lambda Q}PPQQ\xrightarrow{mQQ}PQQ
 \xrightarrow{P\ell}PQ .
\end{equation}
\end{proposition}

\begin{proof}
In $\W$ the $n$-ary fold on $PQ$ sends each input letter to the
unique output of its colour. Sorting gives \eqref{eq:mul}. Transport
the free adjunction monad along its identification with $PQ$, with
unit $k=yQ\circ i$. Use the canonical pointing by this unit.
Its multiplication $\mu$ is geometric by the counit in
\eqref{eq:geom}. We check that $\mu$ is admissible for the fold.

A subset omitting an entire $PQ$-block inserts $k$ in that block.
The unit law reduces the restriction to the insertion of the remaining
subword, with identity map on its image. Suppose both blocks
contribute. Write $h_C:E_b C\to PQC$ for the insertion in the
second block. The insertion into $PQPQC$ is determined by the
part of the first block that remains.
\[
\begin{array}{c|l|l}
 \text{first block}&\text{insertion}&\text{property}\\ \hline
 PQ & PQ(h_C) & \text{geometric}\\
 P & P(i_{PQC}\circ h_C) & \text{cocontinuous}\\
 Q & y_{QPQC}\circ Q(h_C) & \alpha\text{-lex}
\end{array}
\]
The last row uses exactness of Yoneda on $QPQC$. Postcomposition
with $\mu_C$ preserves the indicated properties. This verifies the
tests for all subsets containing both colours.

For the pure cases put $d_P=P i$, $d_Q=yQ$, $\mu^P=m$, $\mu^Q=\ell$.
Write $*$ for horizontal composition. For $R=P,Q$ both maps
$\mu(d_R*d_R),d_R\mu^R:RR\to PQ$ preserve the $R$-operation by
the table and the definition of $d_R$. They agree along $\eta^R R$,
since
\[
 \mu(d_R*d_R)(\eta^R R)\simeq\mu(k*d_R)
          \simeq\mu(kM)d_R\simeq d_R\simeq d_R\mu^R(\eta^R R).
\]
Free extension identifies them, giving the required factorization.
The pointed comparisons lift along the fully faithful insertions.

Now pull $\pi$ back along the operator map classifying the formal
monoid $PQ$. Normalize the pointed monad $M$ on the powers of $PQ$
by the identification from \eqref{eq:geom}, as in
Theorem~\ref{thm:coherent}. Admissibility of the unit and multiplication
implies admissibility of all operations by substitution. Thus $M$ and
the realized monoid give sections with the same tensor transports.
Applying \eqref{eq:relative} to the pullback relative to the powers
identifies them as associative algebras by an equivalence inducing
the identity on $PQ$.

The inclusions of the two letters into $PQ$ in $\W$ realize to
monad maps $d_P:P\to M$ and $d_Q:Q\to M$. Their ordered products
satisfy
\[
 \mu(d_P*d_Q)\simeq\id_{PQ},\qquad
 \mu(d_Q*d_P)\simeq\lambda.
\]
Indeed, the first composite is the identity on positions of $PQ$
and the second is the generating crossing. These identities are
part of the same monoidal realization.
\end{proof}

\begin{corollary}\label{cor:independence}
For $\mathcal E\subseteq\alpha\subseteq\Phi$, the categories
$\Log_{\mathcal E}$, $\Log_\alpha$ and $\Log_\Phi$ agree over $\B$.
Consequently
\[
              P Q_{\mathcal E}\simeq P Q_\alpha\simeq P Q_\Phi
\]
as monads on $\B$.
\end{corollary}

\begin{proof}
Let $E$ be cocomplete with the elementary limits. Its underlying
category has small conical colimits and hence splits coherent
idempotents \cite[Corollary~4.4.5.16]{HTT}. Its image under Yoneda
in ambient presheaves is therefore closed under retracts. It is
closed under the elementary limits by representability. By
Remark~\ref{rem:retract} it is closed under all $\Phi$-limits.
A functor between such categories preserving the elementary limits
preserves every $\Phi$-limit by the comparison argument in
Proposition~\ref{prop:big}. Apply this both to $e_E:PE\to E$
and to functors between logoi. This proves the assertion on
objects and morphisms. The monad assertion follows by uniqueness
of the left adjoint to the common forgetful functor and
Proposition~\ref{prop:composite}.
\end{proof}

\subsection{The difference before cocompletion}

Write $C_\alpha(A)=(Q_\alpha A)^\op$ inside $[A,\hV]$.
Although the weights in $\Omega$ must have compact domain,
one such domain suffices to split all coherent idempotents.

\begin{proposition}\label{prop:idem}
For every large $A$, both $C_\Omega(A)$ and $C_\Phi(A)$ are
the retract closure of $C_{\mathcal E}(A)$. For small $A$ over
$\V$ they identify with $\modu(A)^\omega$ on underlying categories.
An enriched category admits $\Omega$-limits if and only if it
admits $\Phi$-limits, or equivalently if it has the elementary
limits and its underlying category is idempotent complete.
Between such categories an elementary-limit-preserving functor
preserves all $\Phi$-limits. In particular $Q_\Omega\simeq Q_\Phi$
as monads.
\end{proposition}

\begin{proof}
Let $I$ have one object and two endomorphisms $1,p$ with $p^2=p$.
Use the finite simplicial set $K=\operatorname{sk}_3 NI$.
The $\infty$-category $L$ presented by $K$ is compact. Indeed,
finite simplex attachments present finite colimits in
$\mathsf{Cat}_\infty$, since the boundary inclusions are
cofibrations in the Joyal model structure. The ordinals are
compact since filtered colimits of complete Segal spaces are
computed levelwise, as in Lemma~\ref{lem:seg} for spaces.
By \cite[Theorem~8.5.9.4]{Kerodon} the inclusion $K\to NI$
factors as an inner anodyne map followed by a functor admitting
a section. Thus $NI$ is a retract of $L$ in $\mathsf{Cat}_\infty$,
so it too is compact.

Take $D=\V[NI]$. It is compact by Lemma~\ref{lem:seg} and
change of base. In
$\modu(D)\simeq\Fun(NI,\V)$ the constant unit $T$ is a
retract of $h=D(*,-)$. Indeed, in sets the inclusion of the
element $p$ in $I(*,*)$ is natural since $p$ is absorbing,
and the projection to a singleton splits it. Apply the functor
sending a set to the corresponding coproduct of copies of $\one$.
Thus $T$ is compact, so $(D,T)\in\Omega$.

Every retract $Y$ of $X$ in ambient copresheaves is the colimit
of the coherent idempotent on $X$ given by the retraction
\cite[Corollary~4.4.5.7 and Proposition~4.4.5.12]{HTT}.
This is a $T$-weighted colimit by Corollary~\ref{cor:elem},
since $I^\op\cong I$. Change of base takes $D$ to the free
$\hV$-enrichment of $NI$ and preserves the splitting above,
since the free hom formula uses only small coproducts of the unit
and the underlying category is unchanged by enlargement.
The diagram lands in any replete full subcategory
containing $X$, so $C_\Omega(A)$ is closed under retracts.

Conversely, the retract closure of $C_{\mathcal E}(A)$ is closed
under tensors by compact objects and finite conical colimits. For
the latter it suffices to check the initial object and pushouts.
A span of retracts is a retract of a span in $C_{\mathcal E}(A)$.
Given sections $s_i$ and retractions $r_i$, lift each arrow
$f:X_0\to X_i$ to $s_i f r_0$. The homotopies $H_i:r_i s_i\simeq\id$ give
maps of spans in both directions. The composite on the original
span is homotopic to the identity in the functor category. On
each leg the square $(t,u)\mapsto H_i(t)fH_0(u)$ compares the
two orders of contraction, and both squares use the same $H_0$
at the common source. There are no further composites to check.
Taking pushouts proves the claim. By the colimit version of
Remark~\ref{rem:retract} this subcategory is closed under ambient
$\Phi$-colimits.
Together with
$\mathcal E\subseteq\Omega\subseteq\Phi$ this proves both
equalities. For small $A$ the same remark identifies the closure
with the compact modules.

For limits apply the splitting argument to the opposite Yoneda
image in $[A^\op,\hV]^\op$ with the same weight $T$. If $A$ admits $\Omega$-limits, its
Yoneda image is closed under them, hence under retracts. Thus
$A_0$ is idempotent complete. Conversely, if $A_0$ is idempotent
complete then every retract of a representable is representable,
by full faithfulness applied to its coherent idempotent diagram.
With elementary limits this gives closure under $\Phi$-limits by
Remark~\ref{rem:retract}. The preservation assertion follows by
the comparison argument of Proposition~\ref{prop:big}. The two
free adjunctions now have the same forgetful functor.
\end{proof}

Even in the stable case, $Q_{\mathcal E}A\to Q_\Omega A$
need not be an equivalence.
Let $k$ be a field in $\U$ and $\V=\modu_{Hk}$, whose compact objects
are the perfect modules \cite[Proposition~7.2.4.2]{HA}.
Let $J$ be the completion of the one-object enriched category
with endomorphism algebra $R=Hk\times Hk$. Every object of $J$ is equivalent
to the chosen one.
Then $\modu(J)$ is the category of $R$-modules, or pairs of
$Hk$-modules \cite[Example~4.108]{BiEnr}.
The corepresentable corresponds to $(Hk,Hk)$.
In $(Q_{\mathcal E}J)^\op$ every pair consists of perfect modules
of equal Euler characteristic. Finite colimits preserve this
condition by additivity, and tensoring by a perfect module
multiplies both Euler characteristics by the same integer.
The summand $W=(Hk,0)$ is compact as a retract of $R$.
By Proposition~\ref{prop:idem} it belongs to $(Q_\Omega J)^\op$.
Its Euler characteristics are $1$ and $0$, so
$Q_{\mathcal E}J\to Q_\Omega J$ misses $W$.

\section{Algebras and enriched evaluation}\label{sec:algebras}

Let $E$ have small weighted colimits and $\alpha$-limits.
As in the space-valued case \cite[Proposition~7.1]{Previous},
the mixed equation detects exactness. More precisely, $e_E$ is
$\alpha$-lex if and only if there is an equivalence of enriched
functors $QPE\to E$
\begin{equation}\label{eq:mixed}
 a_E Q e_E\simeq e_E P a_E\,\lambda_E.
\end{equation}
Indeed, by Lemma~\ref{lem:four} the right side is $e_E a_{PE}$.
If $e_E$ preserves the limits, naturality of evaluation gives
\eqref{eq:mixed}. Conversely, apply the equation to the formal
limit cone on $i_{PE}D$ for each diagram $D$ in $PE$ with weight in $\alpha$.
The two images are respectively a limit cone on $e_E D$ and
the image of the limit cone on $D$. Their equivalence shows that
$e_E$ is $\alpha$-lex. Here and below equivalences of enriched
functors transport weighted cones, including the weight maps.

When \eqref{eq:mixed} holds, both functors are $\alpha$-lex
and restrict along $i_{PE}$ to $e_E$. By \eqref{eq:adj} the
space of comparisons together with an identification of their
restriction with $\id_{e_E}$ is contractible.
An arbitrary path in \eqref{eq:mixed} need not itself specify
coherent algebra data. We now establish the comparison of
algebras by monadicity. For a monad $T$ on an $\infty$-category
$\mathcal C$, $\Alg_T(\mathcal C)$ denotes the $\infty$-category
of coherent left $T$-modules for the evaluation action of
$\End(\mathcal C)$ on $\mathcal C$.

\subsection{Transporting a weighted cocone}

In the split realization argument of \cite[Lemma~6.1]{First},
one retracts a space of cocone maps from a contractible space.
For enriched colimits the assertion concerns an entire hom object.
Applying $\Gamma$ gives enough information to construct a comparison.
We then prove it invertible by a retraction in the enriching category.

\begin{lemma}\label{lem:split}
Consider a simplicial diagram $X_\bullet$ of enriched categories
admitting colimits of a fixed weight $W$ and functors preserving
them. Assume that after forgetting the colimit structure it has
a split augmentation to $C$ in $\B$. Then $C$ admits the colimits
and $q:X_0\to C$ preserves them. The dual statement holds for limits.
\end{lemma}

\begin{proof}
Let $s:C\to X_0$ and $u:X_0\to X_1$ be extra degeneracies, with
\[
 \delta:qs\simeq\id,\quad d_0u\simeq\id,\quad
 d_1u\simeq sq,\quad qd_0\simeq qd_1.
\]
Take a diagram $D:J^\op\to X_0$ with universal $W$-cocone
$h:W\to X_0(D-,x)$. Choose a universal cocone $H$ on $uD$.
There is a comparison $t:H\to uh$ of weighted cocones. In fact
applying $\Map(\one,-)$ to the hom-object equivalence defining
$H$ at $ux$ gives an equivalence of spaces whose fibre at $uh$
is the space of these comparisons. The map $d_0t$ compares
universal cocones after transport along $d_0u\simeq\id$.
It is invertible, so $qd_1t$ is invertible by $qd_0\simeq qd_1$. Write
$v=d_1t:d_1H\to sqh$ and let $x'$ be the vertex of $d_1H$.
Thus $d_1H$ is universal, and the vertex map
$qv:qx'\to qsqx$ is invertible. Define the equivalence
\[
                 w=\delta_{qx}\circ qv:qx'\longrightarrow qx .
\]

For a cocone $p$ on $B:J^\op\to Y$ with vertex $z$ the universal
property is tested by the morphism of hom objects
\[
 c_p(y):Y(z,y)\longrightarrow
 \underline{\operatorname{Hom}}_{[J,\hV]}(W,Y(B-,y)).
\]
Use $\V$ in place of $\hV$ in the locally small case. In $\operatorname{Arr}(h(\hV))$, the arrow category of the homotopy category of the base, we have a retraction
\[
        c_{qh}(y)\longrightarrow c_{d_1H}(sy)
                   \longrightarrow c_{qh}(y).
\]
On the sources of these arrows the two morphisms are
\[
 C(qx,y)\longrightarrow X_0(x',sy)\longrightarrow C(qx,y),
 \qquad f\longmapsto s(f)v,\qquad
 g\longmapsto \delta_y\,q(g)\,w^{-1}.
\]
These formulas specify maps of hom objects by enriched functoriality
and composition. On the targets apply
$\underline{\operatorname{Hom}}(W,-)$ to the hom-diagram maps
induced by $s$ and by $g\mapsto\delta_y\,q(g)\,\delta_{qD}^{-1}$,
identifying $d_1uD$ with $sqD$. The first square commutes because
$v$ compares the cocones. For the second,
applying $q$ to this comparison gives a map into $qsqh$. Then
naturality of $\delta$ gives
$w_* qd_1H\simeq(\delta_{qD})^* qh$ as cocones on $qsqD$. The composites
are identities in the homotopy category by naturality of $\delta$
and cancellation of $qv$.

Since $d_1H$ is universal, $c_{d_1H}(sy)$ is invertible, so its
retract $c_{qh}(y)$ is invertible. This proves enriched universality
for $qh$. Every diagram in $C$ lifts up to equivalence along $s$,
giving existence. Passing to opposites gives the limit assertion.
\end{proof}

\begin{lemma}\label{lem:desc}
Let $E\in\Log_\alpha$ and let $C$ admit small weighted colimits
and $\alpha$-limits. Suppose $q:E\to C$ preserves both. If $q$ has a section $s$ in $\B$ then
$C\in\Log_\alpha$.
\end{lemma}
\begin{proof}
The two cocontinuous extensions of $q$ give $e_C Pq\simeq q e_E$.
The right side is $\alpha$-lex. Lift a diagram in $PC$ with weight in $\alpha$ by
$Ps$ and take its limit in $PE$. By Theorem~\ref{thm:dist} the
functor $Pq$ takes this to a limit on the given diagram since
$Pq\,Ps\simeq\id$. The composite $e_C Pq$ takes that same limit
to a limit. Thus $e_C$ is $\alpha$-lex. No preservation property
of $s$ is required.
\end{proof}

\subsection{The categories of algebras}

\begin{theorem}\label{thm:em}
There are equivalences over $\B$
\[
 \Alg_Q(\B)\simeq\Lex_\alpha,\qquad
 \Alg_P(\B)\simeq\Coc,\qquad
 \Alg_{PQ}(\B)\simeq\Log_\alpha\simeq\Alg_{\barP}(\Lex_\alpha).
\]
\end{theorem}
\begin{proof}
For each of the three forgetful functors to $\B$, the left
adjoint is given by \eqref{eq:adj} or \eqref{eq:geom}. Each
forgetful functor reflects equivalences, since an inverse to an
equivalence preserves every existing weighted limit and colimit.
Given a splitting after forgetting, apply Lemma~\ref{lem:split}
to every prescribed weight, using the same augmentation $q$
for all weights. For logoi also apply
Lemma~\ref{lem:desc}. This places the augmentation object in the
structured category. Every augmentation arrow lies there too,
since it factors up to equivalence through $q$ by a face composite.
All simplices with the required edges are retained. To check that
this cocone is colimiting, use absoluteness of split realizations
\cite[Remarks~4.7.2.3--4.7.2.4]{HA}. The resulting mapping space equivalence
\[
 \Map_\B(C,Z)\simeq\lim_{[n]\in\Delta}\Map_\B(X_n,Z)
\]
restricts to the specified components. A map $h:C\to Z$ preserves
the structures exactly when $hq$ does, since one can lift a
diagram by $s$ and use the image under $q$ of its universal cone.
On the right all components are restrictions of the degree-zero
one. Since the allowed subspaces are unions of components,
this condition on points also gives the asserted restriction on
spaces. The same proof works for $V:\Log_\alpha\to\Lex_\alpha$
because a splitting in $\Lex_\alpha$ is also one in $\B$ and
its underlying augmentation is already a realization in
$\Lex_\alpha$.
This verifies the hypotheses of Barr--Beck \cite[Theorem~4.7.3.5]{HA}.

Proposition~\ref{prop:composite} identifies the monad over $\B$.
For $V$, the canonical $P$-action on the underlying functor of
logoi has components $e_E$, hence restricts to a coherent
$\barP$-action by the same edge argument as in
Theorem~\ref{thm:dist}. The comparison at $A\in\Lex_\alpha$
is $m_A\,P y_A\simeq\id_{PA}$. The endomorphism monad criterion
\cite[Proposition~4.7.3.3(2)]{HA} identifies the adjunction monad
with $\barP$. On an $\alpha$-logos the composite action is
$e_E\,P a_E:PQE\to E$ by \eqref{eq:geom}. Along the two maps
of monads at the end of Proposition~\ref{prop:composite} its
restrictions are
\[
 e_E\,P a_E\,P i_E\simeq e_E,\qquad
 e_E\,P a_E\,y_{QE}\simeq e_E\,y_E\,a_E\simeq a_E .
\]

These identifications recover the two forgetful functors, including
their coherences. Indeed, the structured subcategories are closed
under equivalences of objects. They contain every equivalence between
their objects and every simplex whose edges they contain. The
corresponding cores of functor categories are therefore unions of
components in the underlying cores, so a lift of the underlying
functor, once it exists, is unique up to contractible choice.

Similarly, the homotopy fibre at $E$ of
$\Alg_{PQ}(\B)^\simeq\to\B^\simeq$ is contractible if $E$ is an
$\alpha$-logos and empty otherwise. This computes the space of
coherent actions with identified underlying object. Write it as
$S_{PQ}(E)$ and define $S_P(E),S_Q(E)$ similarly. For a logos,
\[
                 S_{PQ}(E)\longrightarrow S_Q(E)\times S_P(E)
\]
has contractible fibres since all three spaces are contractible.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Proposition~\ref{prop:weight} and Corollary~\ref{cor:elem} identify
the compact scale and its bounds. Theorem~\ref{thm:dist} gives
preservation and the lifted monad, and Theorem~\ref{thm:coherent}
realizes the crossing. Proposition~\ref{prop:composite} compares
the composite with the adjunction monad. Theorem~\ref{thm:em}
identifies its algebras.
\end{proof}

\section{Presentable enriched categories}\label{sec:present}

The following criterion is an enriched $\infty$-categorical
counterpart of \cite[Propositions~2.4 and 2.6]{GarnerLack}.
It gives the localization criterion proposed in
\cite[pp.~2290--2291]{AJ} with the weights of \eqref{eq:weights}.

In this section $E$ is a presentable $\V$-category. Concretely,
$E_0$ is presentable relative to $\U$ with a $\V$-action
preserving small colimits separately and the associated closed
enrichment. It has small weighted limits and colimits. Ordinary
limits and colimits are conical, by the tensor and cotensor
adjunctions. For the relation with enriched presentability see
\cite[Theorem~5.10]{Heine}. By an accessible $\alpha$-lex localization
we mean an enriched adjunction $L\dashv N$ with $L$ preserving
$\alpha$-limits, $N$ fully faithful and $N$ preserving
$\rho$-filtered colimits for some small regular $\rho$. The left
adjoint is automatically accessible. All sizes here refer to $\U$.

\begin{theorem}\label{thm:present}
For every scale $\mathcal E\subseteq\alpha\subseteq\Phi$ the
following conditions on $E$ are equivalent.
\begin{enumerate}
\item $e_E:PE\to E$ preserves $\alpha$-limits.
\item $E$ is an accessible $\alpha$-lex enriched localization of
$PA$ for a small $\V$-category $A$.
\item $e_E$ preserves all limits of fibrewise compact weight.
\end{enumerate}
In particular, the localization and evaluation criteria coincide
for the compact scale $\Omega$ of \eqref{eq:weights}.
\end{theorem}

\begin{proof}
By the retract argument in Corollary~\ref{cor:independence},
applied to $PE$ and $E$, the evaluation is
$\alpha$-lex if and only if it is $\Phi$-lex. This proves the
equivalence of (1) and (3). The argument below uses descent
along a split map (Lemma~\ref{lem:desc}) and is independent of
the coherence and monadicity theorems.

If $L:PA\rightleftarrows E:N$ is as in (2), $PA$ is an
$\alpha$-logos for any small $A$. Indeed, its presheaves have all
small limits, and $e_{PA}$ is restriction by \eqref{eq:multpoint},
with source limits computed ambiently. Apply Lemma~\ref{lem:desc}
to $q=L$ and $s=N$.

For the converse, assume (1) and choose a small regular $\theta$ exhibiting
$E_0$ as $\ind_\theta(E_0^\theta)$ and take a small skeleton of
the full subcategory $E_0^\theta$. Enlarge it to a small full enriched
subcategory $j:A\hookrightarrow E$ by closing under finite limits,
finite colimits, tensors and cotensors by $d\in\D$. The construction
in Section~\ref{sec:local} applies also to the dual operations.
The underlying $A_0$ is dense. To recall why, the restricted
ordinary nerve for $E_0^\theta$ is fully faithful by the
Ind-presentation. For any $X\in E_0$ the nerve on $A_0$ is the
right Kan extension of that restriction, since at $a\in A_0$
the formula for the Kan extension is the space of maps between
the restricted nerves of $a$ and $X$. Restriction thus computes
maps between the larger nerves as well.

Consider the enriched adjunction
\[
 L=e_E\,P j:PA\rightleftarrows E:N,\qquad
 N X(a)=E(ja,X).
\]
It follows from the enriched colimit formula, since $L$ takes the
presheaf $Z$ to $Z\otimes_A j$. The functor $L$ is $\alpha$-lex
by Proposition~\ref{prop:local} and (1). In fact, $j$ preserves
the elementary limits, which already makes $Pj$ preserve all
$\Phi$-limits.

To prove full faithfulness of $N$ we use the density argument
of \cite[Theorem~7.2(ii)--(iv)]{Kelly}. Apply Theorem~\ref{thm:flat}
to $NX:A^\op\to\V$. The required cotensors in $A^\op$ are tensors
in $A$, and the required finite limits are finite colimits there.
They are preserved by $E(j-,X)$. Its element index in
\eqref{eq:density} is $A_0\times_{E_0}(E_0)_{/X}$, the category of arrows
$ja\to X$. We obtain
\[
 NX\simeq\colim_{(ja\to X)}y_Aa,\qquad
 LNX\simeq\colim_{(ja\to X)}ja\simeq X.
\]
The last equivalence is the counit by construction. Ordinary
density makes it invertible. Hence the enriched right adjoint is
fully faithful.

Finally, take a common small regular cardinal $\rho$ for which
all objects $d\otimes ja$ with $a\in A$, $d\in\D$ are
$\rho$-compact in $E_0$. Such a bound exists since this is a small
family in a presentable category. The identity
\[
 \Map_\V(d,NX(a))\simeq\Map_{E_0}(d\otimes ja,X)
\]
shows that the $\rho$-filtered colimit comparison for $N$ is an
equivalence after evaluation at any $a$ and testing by every $d$.
These tests jointly detect equivalences, proving (2).
\end{proof}

\subsection{What the compact tests see}

Return to $B(b,f-)$ in \eqref{eq:first}. For $\V=\Spc$ the unit
alone detects equivalences, so ordinary elements give the desired
presentation. In $\mathsf{Cat}_\infty$ with cartesian product,
categories presented by finite simplicial sets are compact and
generate under filtered colimits. Their compactness was proved in
Proposition~\ref{prop:idem} by attaching simplices.
Every simplicial set is the filtered union
of its finite simplicial subsets. Compact objects are therefore
retracts of these finite presentations. Finite simplicial sets are closed under products and categorical
localization preserves products, so \eqref{eq:hyp} holds. For the
walking arrow $d=[1]$, the lower row of \eqref{eq:chain} sees the
core of an arrow category. This restores the arrows lost by taking
the core at $c$ alone.

In spectra the unit can miss negative homotopy groups. Finite spectra
and their retracts are compact and closed under smash products.
Cotensors by suspensions and desuspensions of the sphere let the
unit test recover maps in every degree. In both examples compact
objects serve twice. Varying the cotensor in \eqref{eq:chain} recovers
the enriched functor. Compactness of tensor products makes $[d,-]$
preserve filtered colimits. It is this second fact that allows the
resulting colimit of evaluations in \eqref{eq:first} to pass through
a limit of compact weight.

\end{document}